\documentclass[11pt,a4paper]{article}
\usepackage[textwidth=158mm,textheight=242mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Vinogradov's Three-Primes Theorem with Almost Equal Summands Above 22/41},
  pdfauthor={Peiwei Wu and Qian Peng}}
\hypersetup{pdfcreationdate={D:20270101},pdfmoddate={D:20270101}}
\ifdefined\XeTeXversion
\makeatletter
\AtBeginDocument{%
  \edef\paperid{\pdf@filemdfivesum{\jobname.tex}}%
  }
\makeatother
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem*{corollary}{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PP}{\mathbb P}
\title{Vinogradov's Three-Primes Theorem with\\Almost Equal Summands Above \(22/41\)}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 31, 2026; revised January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove unconditionally that, for each fixed $\theta>22/41$, every
sufficiently large odd integer $N$ is a sum of three primes lying within
$N^\theta$ of $N/3$. Thus one may take $\theta=0.537$.
The proof requires a lower bound for primes in arithmetic progressions
and a Fourier majorant of mass less than three times that lower bound.
For the lower bound we combine the large-values estimate of Guth and
Maynard with a twisted fourth moment for Dirichlet characters. We
classify the products of Dirichlet polynomials for which these estimates
can fail to give a saving. A signed sieve weight cancels their
coefficients, including those arising when some of six factors split
into pairs. For the majorant an additive phase can translate the
interval of Mellin integration far from the origin. We construct a
nonnegative divisor weight admitting a bilinear decomposition that
still gives a saving on these intervals. Rational bounds for the two
sieve integrals give a local relative density greater than $0.33390$.
A transference argument on compact abelian groups converts the excess
over $1/3$ into a representation of each odd target.
\end{abstract}

\section{The theorem and the two sieve estimates}\label{sec:1}

\begin{theorem}\label{thm:main}
For every fixed $\theta>22/41$ and every sufficiently large odd integer
$N$, there exist primes $p_1,p_2,p_3$ such that
\[
 N=p_1+p_2+p_3,\qquad |p_i-N/3|\le N^\theta\quad(1\le i\le3).
\]
\end{theorem}

Matom\"aki, Maynard and Shao~\cite[Theorem~1.1]{MMS} proved this
for $\theta>11/20$. Under the generalised Riemann hypothesis (GRH) for
Dirichlet $L$-functions, Wolke~\cite[p.~238]{Wolke} obtained deviations
$O_\varepsilon(\sqrt N(\log N)^{7+\varepsilon})$ for $0<\varepsilon<1$.
Alp\"oge~\cite{Alpoge} announced a proof of this hypothesis in
November 2026. Sutherland's independent checks
\cite[statements 3--5]{Sutherland} cover every modulus and character.
Together with Wolke's theorem, the announced result gives every fixed
$\theta>1/2$, since $(\log N)^8=o(N^{\theta-1/2})$.
Our sieve proof is independent of Dirichlet GRH. Its estimates require
$\theta>22/41$, and the starting point may be ineffective because of
Siegel--Walfisz.

The role of $1/3$ is illustrated by the example in~\cite[\S2]{MMS}.
If the phases $\xi p\bmod 1$ of the available primes lie in an arc
of length less than $1/3$, their triple sums miss an arc.
We cancel exceptional products to obtain a lower bound for primes in
progressions and construct a separate majorant of small mass to control
the Fourier transform. Local transference then gives each odd target.

\subsection{Why the two estimates are different}

Green~\cite{Green} used transference to find progressions in the primes.
For the prescribed sum, the criterion of Matom\"aki, Maynard and
Shao~\cite[Theorem~2.1]{MMS} requires lower bounds down to length
$X^{\theta-\varepsilon}$. We work at fixed fractions of $H=X^\theta$
with a more slowly growing modulus $W$.
After fixing a unit class modulo $W$ and writing $n=Wm+b$, we need
relative density above $1/3$ on each fixed subinterval and in each
fixed residue class of $m$. We prove the requisite implication directly.

The difference between the weights is already apparent in a product
of five Dirichlet polynomials of length $X^{1/5}$. Write $X^t$ for
the height and $X^{1-B}$ for the size of the unnormalised product.
With equal losses, the mean square and the large-values estimate of
Guth and Maynard~\cite{GM} on pairs both allow equality at
$(t,B)=(34/75,4/15)$. The five-factor example
occurs in work of Matom\"aki and Ter\"av\"ainen
\cite[\S2.1, p.~1210]{MT23} on the M\"obius function. In that setting
Fabbian~\cite[\S1.4, p.~3]{Fabbian} computes the crossing
$(5t,1-B)=(34/15,11/15)$. His Remark~6.2 explains the difficulty
for primes, for which one cannot extract a small prime divisor.

Our lower weight removes the five-factor contribution before taking
absolute values. This changes other coefficients too. Ten slots of
equal logarithmic length admit $945$ pairings. The five-factor
correction thus removes $945\cdot4!/9!=1/16$ of the original
ten-slot coefficient. Splitting some of six slots in two leads to
several interacting corrections.

For the upper weight a fourth moment taken from the origin would cost
too much on a distant interval. If both parts of a bilinear split
have length exponent at least $t_0=19/41$, the mean square leaves the
equal split of the loss. Applying Huxley's estimate to powers of the
short factor and to the remaining product excludes that split.
Sections~\ref{sec:4}--\ref{sec:5} treat the cancellations and
Sections~\ref{sec:6}--\ref{sec:7} the translated integrals.

\subsection{Normalisation and local estimates}

Given the exponent $\theta_0$ in the theorem, choose
$22/41<\theta<\min(\theta_0,41/75)$. It suffices to work with
$X=N/3$, $L=\log X$, $H=X^\theta$ and $e(t)=\exp(2\pi it)$.
Before choosing any logarithmic powers fix
\[
 t_0=\frac{19}{41},\quad 1-\theta<\tau<t_0,\quad
 c=1-2t_0=\frac3{41},\quad s=5c=\frac{15}{41},\quad \eta=10^{-6}.
\]
The value of $t_0$ comes from the case of four large factors and
two smaller ones. The two extra terms in the twisted moment bounds sum
to at most $2(1-2s)-t_0=c$ when both are positive. The strict gain
from $\tau<t_0$ will force their sum to exceed $c$.
Throughout, terminating decimals denote rationals. Write
$\Psi(u)=\psi((u-X)/H)$, where $\psi$ is smooth with compact support.
We prove the following estimates together.

\begin{proposition}\label{prop:two}
There are constants $\alpha_X^\pm\to\alpha^\pm$ with
\[
 \alpha^->0.99409,\qquad 0<\alpha^+<2.97720,
\]
and a weight $U\ge\ind_{\PP}$ on $(X/2,2X)$ with the following properties.

\smallskip
\noindent\textup{(i)} For fixed $D,A>0$, if $q\le L^D$, $(b,q)=1$
and $\psi\ge0$, then
\begin{equation}\label{eq:1}
 \sum_{n\equiv b\bmod q}\ind_{\PP}(n)\Psi(n)
 \ge \frac{\alpha_X^-}{\varphi(q)L}\int\Psi(u)\,du-O_A(HL^{-A}).
\end{equation}

\noindent\textup{(ii)} For each $A>0$ there are $K,J>0$ such that
on the arcs $\alpha=a/q+\xi$, $(a,q)=1$, $q\le L^K$,
$|\xi|\le L^J/H$, we have
\begin{equation}\label{eq:2}
 \sum_n U(n)\Psi(n)e(\alpha n)=
 \frac{\mu(q)}{\varphi(q)}\frac{\alpha_X^+}{L}
       \int \Psi(u)e(\xi u)\,du+O_A(HL^{-A}).
\end{equation}
Off these arcs the sum is $O_A(HL^{-A})$. The formula on the arcs
holds for any prescribed fixed powers of $L$ bounding $q$ and $H|\xi|$.
\end{proposition}

The weight and the masses are independent of the twist and of the
requested error power. Uniformity is over smooth tests with common
compact support and uniform bounds for each required derivative.
Constants may depend on this family and the fixed parameters, including
$D,\theta,\tau$. Only (i) requires a nonnegative test. The exact masses
depend on $X$. Their limits, evaluated in Section~\ref{sec:8}, satisfy
$3\alpha^- -\alpha^+>0.00507$ even with the bounds stated here.

\section{Separating the factors of rough numbers}\label{sec:2}

The two weights use the same expansion over integers free of small prime
divisors. At low heights its logarithm exposes primes, so that the main term
can be evaluated by the prime number theorem in progressions. At high
heights we expand the logarithm in the opposite direction. Each rough
variable then supplies one variable with a smooth weight. This distinction
will allow us to apply fourth moments to individual factors.

Let $*$ denote Dirichlet convolution with identity $\mathbf e_1$. Put
\[
 R(n)=\ind_{\{p\mid n\ \Rightarrow\ p>X^\eta\}},\qquad D_0=R-\mathbf e_1,\qquad
 P=\log_* R=\sum_{j\ge1}\frac{(-1)^{j-1}}{j}D_0^{*j}.
\]
The Euler product gives $P(p^a)=1/a$ for $p>X^\eta$, and zero elsewhere. We
write $\exp_* F=\sum_{j\ge0}F^{*j}/j!$ for $F(1)=0$, with $F^{*0}=\mathbf
e_1$. On $n\asymp X$ all the expansions below have bounded order, since
every nontrivial rough variable exceeds $X^\eta$. We insert a smooth outer
factor $b_0(n/X)$, supported in $(1/2,2)$ and equal to one near 1.
Throughout the polynomial estimates $\chi$ is a Dirichlet character of
modulus $q\le L^D$.

\subsection{Blocks and smooth variables}

A rough variable is a variable carrying $R$ or $D_0$. In each use of $D_0$
impose a smooth cutoff zero below $X^\eta/2$ and one above $X^\eta$ on $R$.
We use
\[
        R(r)=\sum_{dm=r,\ P^+(d)\le X^\eta}\mu(d)
\]
with $P^+(1)=1$. The smooth variable $m$ left by this expansion is
called free. We use dyadic partitions with uniformly bounded smooth
profiles after rescaling. Ordering the prime factors of squarefree $d$
makes the decomposition unique and leaves the interior primes free of
comparison phases. Read them in decreasing order,
ending each block as soon as its product reaches $X^{4\eta}$. A full block
$v$ lies in $[X^{4\eta},X^{5\eta}]$ and satisfies $v/P^-(v)<X^{4\eta}$ where
$P^-$ denotes the least prime factor. There is at most one final incomplete
block of size below $X^{4\eta}$, possibly 1. Consecutive blocks satisfy
$P^-(v_i)>P^+(v_{i+1})$, with no comparison to a unit. Removing the
least prime recovers the product just before the first crossing, so
these conditions also suffice. The list for $d=1$ is empty.

Separate each comparison between consecutive blocks by Fourier expansion of
a positive difference of integer labels on a cyclic group of order $4\lceil
X^\eta\rceil+4$. By the geometric progression bound the sum of absolute
coefficients is $O(L)$. Indeed the coefficient at a nonzero centred
frequency $k$ is $O(1/|k|)$. Only the first and last primes of a block
receive these phases. Subdivide blocks dyadically. Each free variable or
block after separation will be called a factor. The exponent of its length
$M$ is the limit of $\log M/L$ on a subsequence. A rough variable has just
one free factor, and every block has exponent at most $5\eta$.

In the lower sieve we first combine like coefficients as functions of
the rough variables. Keep only boxes meeting the resulting support,
so the lengths multiply to $X^{1+o(1)}$. Translate the logarithms
to each box, multiply by smooth compact cutoffs equal to one there,
and invert the smooth product restrictions in those coordinates.
Derivatives of each fixed order are uniformly bounded. The transforms
therefore have bounded absolute integral and tails $O_j(Y^{-j})$
outside radius $Y$. We leave the short additive test on the product
intact. In the direct estimate with a long free variable we likewise
keep its smooth amplitude and additive phase together.

On $|t|\asymp V\ge L^E/2$ keep shifts of size at most $V^{1/2}$.
They are fixed on that block and preserve the order of the height.
The discarded time integral costs $\ll L^C V^{1-j/2}$ by the trivial
bound. Summing over dyadic $V$ gives arbitrary logarithmic accuracy
on increasing $j$. The free amplitudes remain smooth. In estimates
uniform in the phases we can integrate against the full absolute
transforms. Thus failure of an integral bound forces failure for some
fixed choice of the parameters, allowing for a fixed power of $L$
from subdivisions, comparisons and separation.

\subsection{Pointwise estimates}

We use Siegel--Walfisz~\cite[\S22]{Davenport} and Khale's
Vinogradov--Korobov region~\cite[Theorem~1.1]{Khale} for Dirichlet
$L$-functions. For fixed $D,F$, taking $E$
sufficiently large gives
\begin{equation}\label{eq:3}
 \sup_{I\subset [P_0,2P_0]}
 \left|\sum_{p\in I}\chi(p)p^{-1-iv}\right|\ll_{D,F} L^{-F},
 \qquad L^E/2\le |v|\le X^3,
\end{equation}
uniformly for $e^{L^{9/10}}\le P_0\le 3X$, with $I$ ranging over intervals.
For $q\ge3$ and $|y|\ge10$ the reciprocal width in Khale's theorem
is $O(\log q+(\log|y|)^{2/3}(\log\log |y|)^{1/3})$. Thus throughout
$|y|\asymp|v|$, including shifts by at most one, we have width
$\gg_D L^{-2/3}/\log L$. In half this strip the local partial
fraction formula and the $O(\log(q(2+|y|)))$ zeros within one unit
of height give $|L'/L|\ll L^{O_D(1)}$
\cite[\S\S14, 16, 19]{Davenport}. For $q=1,2$ use the principal
character modulo 4, restoring the factor at 2 for $q=1$.

Apply truncated Perron to $-L'/L(z+iv,\chi)$ at height $L^K$.
Choose $K$ large in terms of $D,F$, then $E>K+3$. Moving from
$\Re z=1+1/L$ through half the width stays away from the principal
pole and saves $\exp(-\Omega_D(L^{7/30}/\log L))$ on the vertical
line. The horizontals and truncation cost
$O(P_0L^{O_D(1)-K}+L^{O_D(1)})$ before normalisation. Indeed the
integers within one of an endpoint contribute $O(L)$ and the other
nearby terms give a harmonic sum. Remove the higher prime powers and
apply partial summation with $1/(u\log u)$ to the already twisted
von Mangoldt sum.

At $|v|\le L^E$ and $p\ge X^\eta$, Siegel--Walfisz instead permits replacing
prime sums by the principal-character integrals with measure $du/\log u$, to
every fixed logarithmic accuracy after reciprocal normalisation.
Indeed $\log p\ge\eta L$, and a stronger fixed error absorbs both
the character sum over classes and the variation $O(1+L^E)$.

Full blocks save every prescribed power of $L$ pointwise at the heights
of~\eqref{eq:3}. After the two end primes are omitted, the remaining primes
have product at least $X^{2\eta}$. If all the internal primes are below
$Z=\exp(L^{9/10})$, Rankin's trick with exponent $1/\log Z$ bounds the
reciprocal mass by $L^{O(1)}\exp(-2\eta L^{1/10})$, using the Euler product
and $\sum_{p\le Z}1/p\ll\log\log Z$. Otherwise fix the ends and all but the
largest internal prime. The unfixed prime ranges over an interval by
ordering, the block size and the first-crossing condition. It carries no end
phase and has fixed M\"obius sign. Apply~\eqref{eq:3} dyadically and sum the
fixed variables absolutely with reciprocal weights, at most a cost of a
power of $L$. For a solitary incomplete block of positive limiting length
exponent $a$ with no preceding full block, the product exceeds
$X^{a/2}$ eventually. The small-prime tail then saves
$\exp(-(a/2)L^{1/10})$ and the largest prime is free of end phases.

For a smooth free factor of positive length exponent $a$, Poisson summation
on progressions gives arbitrary decay in $|v|$ up to $M^{1/2}$. Above that
height we use van der Corput differencing~\cite[\S\S2.1, 2.3--2.4]{GK}
with $j\ge2$ fixed and $ja>4$. On a progression put $Y=M/q$.
The $j$-th derivative has constant sign and size $\asymp_j D_j$ with
$D_j=|v|Y^{-j}\ll X^{-\delta}$ and $Y^jD_j\gg X^\delta$ for some
$\delta>0$. These two conditions give a power saving on the scale
$Y$, uniformly for subintervals. Indeed for $j=2$ the relative bound
is $\ll\sqrt{D_j}+1/(Y\sqrt{D_j})$. For $j>2$ choose a differencing
length between $\max(1,1/(D_jY^{j-1}))$ and $\min(Y,1/D_j)$, separated
from both by a power of $X$. For shifts $h$ up to this length,
apart from a power-saving fraction at the bottom, $hD_j$ satisfies the
same conditions at order $j-1$. The differenced derivative has size
$\asymp_j hD_j$ by integration, so induction gives the assertion.
More generally Poisson gives
$O_J((1+|v|)^{-J}+X^{-J})$ for the normalised smooth sum if $q|v|/M\ll
X^{-\delta}$, by increasing the number of integrations by parts.

\section{Simultaneous large values}\label{sec:3}

A large integral produces many well-spaced points at which the factors
have prescribed sizes. We record what this forces on their lengths.
The first three bounds use only the length of the time interval.
The fourth moments also use its location.

On the line $1+it$, a separated factor is a polynomial of the form
\[
  F_i(t)=\sum_{n\asymp M_i} u_i(n)\chi(n)n^{-1-i(t+\xi_i)} .
\]
The coefficients here are the smooth free amplitude or the signed block
coefficients, including any end phases. Each is bounded in modulus by a
constant. Each shift $\xi_i$ is fixed on its dyadic height block
$|t|\asymp V$ and satisfies $|\xi_i|\le V^{1/2}$. We intersect an
interval of length at most $X^\tau$ in $L^E\le |t|\le X^2$ with one
such block at a time, at a cost of $O(L)$. For a centred estimate we
also have $|t|\le X^\tau$.

Suppose the integral of the absolute product fails to save a required
power of $L$. On a sequence of failures, take a maximum of the absolute
product on the closure of each occupied unit cell. The sum of maxima
dominates the integral. Keep the parity with larger sum for $1$-spacing.
Points with any factor below $X^{-3}$ contribute $O(X^{\tau-3})$ since
the other factors are bounded. Sort the remaining values into dyadic
levels, only $O(L)$ per factor, and keep a class with largest sum.
Pass to a subsequence with fixed factor count and types, writing
\[
 \begin{gathered}
 M_i=X^{a_i+o(1)},\qquad |F_i(t)|=X^{-\beta_i+o(1)}
 \quad(t\in\mathcal T),\qquad \#\mathcal T=X^{\lambda+o(1)},\\
 a_i,\beta_i\ge0,\qquad \sum_i a_i=1,\qquad
 B=\sum_i\beta_i\le\lambda\le\tau.
 \end{gathered}
\]
The estimates for the values are uniform on the selected set $\mathcal T$.
Indeed the sum of the selected maxima is at least a fixed negative power of
$L$, which gives $B\le\lambda$. We call $\beta_i$ the loss of the $i$-th
factor. For any fixed nonnegative integral multiplicities write $a,\beta$
for the corresponding sums. Put $d=a-2\beta$, $d_i=a_i-2\beta_i$ and
$T=t_0-B$. Thus
\begin{equation}\label{eq:4}
                         \sum d_i=2T+c.
\end{equation}

\subsection{Estimates valid after translation}\label{sec:3.1}

For $|b_n|\le1$, let $R_1$ be the size of a $1$-spaced set in an interval
of length $U=X^\tau$ on which $|\sum_{M<n\le2M}b_n n^{-it}|\ge V_1$. The
ordinary mean square~\cite[Ch.~7]{Mont}, the Montgomery--Hal\'asz--Huxley
estimate and the large-values theorem of Guth and Maynard
\cite[(1.1) and Theorem~1.1]{GM} give
\begin{equation}\label{eq:5}
 \begin{aligned}
 R_1&\ll X^{o(1)}(M^2 V_1^{-2}+UM V_1^{-2}),\\
 R_1&\ll X^{o(1)}(M^2 V_1^{-2}+UM^4 V_1^{-6}),\\
 R_1&\ll X^{o(1)}(M^2 V_1^{-2}+M^{18/5} V_1^{-4}+UM^{12/5} V_1^{-4}).
 \end{aligned}
\end{equation}
Translate the points to $[0,U]$, reversing time if necessary, and
absorb the common phase and the individual shifts into the coefficients
of the product or power. The coefficient of
$n^{-1-it}$ is then bounded by a constant times a fixed divisor function. Of the boundedly many dyadic pieces, one carries a constant
fraction of the value on a constant fraction of the points. On that piece
the reciprocal weights can be removed by multiplying by its length scale and
retaining a bounded factor in the coefficients. Normalising the divisor
bound costs $X^{o(1)}$. Round the endpoints and pad by zeros if necessary.
For a length exceeding the time scale the first bound suffices.

Substitution of $V_1=X^{a-\beta+o(1)}$ in~\eqref{eq:5} gives, whenever $2\beta<B$,
\begin{equation}\label{eq:6}
 d\le T,\qquad d\le T/2+\beta,\qquad
 d\le\max\{5T/8+\beta/2,\ 8\beta-5B/2\}.
\end{equation}
The diagonal term $X^{2\beta+o(1)}$ is too small to account for
$X^{\lambda+o(1)}$ points. The other mean-square and Huxley exponents
are $\tau-d$ and $\tau-2d+2\beta$, so in particular $d\le\tau-B$.
The three exponents in the last bound of~\eqref{eq:5} are
$2\beta,\ 4\beta-2a/5,\ \tau+4\beta-8a/5$, and replacing
$\tau$ by $t_0$ only relaxes the tests. For $a>\tau$ the first estimate
already contradicts $2\beta<B$, and at $a=0$ the inequalities follow
directly. When $B>0$, each positive $a_i$ has positive $\beta_i$, by
applying mean square to a sufficiently high fixed power if $\beta_i=0$.

When $B>0$, call $w=\beta/B$ the share of the product. For $w<1/2$,
intersect the decreasing bound $a\le t_0-(1-2w)B$ with the other bounds for
$a$ from~\eqref{eq:6}. This gives
\begin{equation}\label{eq:7}
 \begin{aligned}
 a&\le h(w)=\frac{4wt_0}{1+2w} &&(1/6\le w<1/2),\\
 a&\le g(w)=t_0\max\left\{\frac{10w}{3+4w},
                    \frac{10w-5/2}{8w-3/2}\right\}
                                         &&(1/3\le w<1/2).
 \end{aligned}
\end{equation}
Indeed the other lines are $t_0/2+(3w-1/2)B$, $5t_0/8+(5w/2-5/8)B$ and
$(10w-5/2)B$, respectively. For the indicated values of $w$ these lines are
nondecreasing in $B$. For smaller shares we may apply the bound at a larger
admissible argument, since all the initial bounds on $a$ are nondecreasing
in $w$ at fixed $B$. The function $h$ is increasing and concave, with
$h(w)<w$ for $3/7\le w\le1/2$, since $4t_0<1+6/7$.
Only the function is evaluated at $1/2$. A product with that share
is outside the hypothesis of~\eqref{eq:6}.

\subsection{Fourth moments on centred intervals}\label{sec:3.2}

Suppose $|t|\le X^\tau$. A free factor with $a_i>\tau$ gives the required
saving by Poisson summation, using the local shifts of Section~\ref{sec:2}.
For $B>0$ the spacing forces the selected dyadic height $V$ to be at least
$X^{B-o(1)}$. For each remaining free factor we claim
\begin{equation}\label{eq:8}
                       d_i\le(\tau-B)/2<T/2.
\end{equation}
For $a_i>0$ write the amplitude as $f(n/M_i)$ and set
$\widetilde f(z)=\int_0^\infty f(x)x^z\,dx/x$. Moving the Mellin
contour to $\Re z=-1/2$ leaves the integral
\[
 \frac{M_i^{-1/2}}{2\pi}\int_{\mathbb R}
 \widetilde f(-1/2+iu) M_i^{iu}
 L(1/2+i(t+\xi_i+u),\chi)\,du,
\]
and possibly a principal residue containing
$\widetilde f(-i(t+\xi_i))$. On the unit neighbourhoods of the
selected points this is negligible by rapid decay, since
$|\xi_i|\le V^{1/2}$ and $V\ge X^{B-o(1)}$.

We recall why the fourth moment of the $L$-function on $[-U,U]$ is
$\ll (1+U)X^{o(1)}$ for $q\le L^D$ and polynomial $U$. For the
primitive inducing character, on a dyadic height interval of scale
$R\ge1$ the smooth approximate functional equation
\cite[Ch.~5, Theorem~5.3 and Proposition~5.4]{IK} gives two sums
with terms $\chi^*(n)n^{-1/2-it}$ and
$\overline{\chi^*(n)}n^{-1/2+it}$ before weighting, the dual sum
multiplied by a phase. Here $\chi^*$ induces $\chi$. For any fixed $\epsilon>0$ one may
truncate at $Y=(qR)^{1/2}X^\epsilon$ with error $O(X^{-2})$.
Indeed with an even auxiliary function $e^{z^2}$ the weights and
their first logarithmic derivatives are
$\ll_A(1+n/\sqrt{qR})^{-A}$ for any fixed $A>0$.
Thus their suprema and total variations are $O(L)$.
For conductor one the polar terms are bounded, and on bounded heights
the same bound for the moment follows by convexity. The missing Euler
factors cost $X^{o(1)}$.

Partial summation reduces the moving weights to maximal prefixes.
For a dyadic subinterval $I$ of $[1,Y]$, square the polynomial and
apply the mean square~\cite[Ch.~7]{Mont}. Its fourth moment is at most
\[
 (R+Y^2)X^{o(1)}\Big(\sum_{n\in I}1/n\Big)^2
\]
by Cauchy's inequality over divisors. Indeed the mean square for length
$Z$ costs at most $O(R+Z\log(2Z))$ times the squared coefficient norm
by summing the off-diagonal kernel $O(Z/|m-n|)$. Each prefix uses
$O(L)$ binary intervals, and the squared masses sum to $O(L^2)$ per
level. Summing over levels and heights and then letting $\epsilon$
decrease gives the stated fourth moment.

Truncate the Mellin integral at $|u|\le V^{1/2}$ by rapid decay and
polynomial growth. H\"older against the absolute transform and
unit-interval Sobolev applied on the selected neighbourhoods give
\[
 X^{B-4\beta_i+o(1)}\le \sum_{t\in\mathcal T}|F_i(t)|^4
       \ll X^{\tau-2a_i+o(1)}.
\]
One may apply Sobolev to $F_i^2$ since differentiation inserts a logarithm
into one smooth weight, at a cost of a power of $L$. This
proves~\eqref{eq:8}, which is immediate for $a_i=0$.

To exclude four large factors accompanied by two smaller ones, we
also need the cost of a twist. For a free factor $i$ and $j\ne i$,
\begin{equation}\label{eq:9}
    2\beta_i+\beta_j<B \quad\Longrightarrow\quad
         2d_i+d_j < T+(2a_j-t_0/2)_+,
\end{equation}
where $x_+=\max(x,0)$. For $a_j=0$ this follows from~\eqref{eq:8} and
$d_j\le0$. If $a_i=0$, then $d_i\le0$ and $d_j\le\tau-B<T$. The latter
bound follows from mean square at the actual height when $2\beta_j<B$,
and otherwise from $a_j\le\tau$.

We use Evans's estimate for partial sums~\cite[Lemma~7.12, (7.4)]{Evans}.
In the range $N_1\le qt$ her proof uses the character mean value
theorem of Harman, Watt and Wong~\cite[Theorem~2]{HWW}. The complementary
range accounts for the last term below. For complex $b_m$ put
\[
 N_\chi(z)=\sum_{N_1<n\le2N_1}\chi(n)n^{-z},\qquad
 M_\chi(z)=\sum_{M<m\le2M}b_m\chi(m)m^{-z}.
\]
For $Q\le U^\epsilon$, $U^\epsilon\le U_0\le U$ and $1\le M,N_1\le
U^{1+o(1)}$, that estimate gives
\[
 \begin{aligned}
 &\sum_{q\le Q}\frac1{\varphi(q)}\sum_{\chi\bmod q}\int_{U_0}^U
 |N_\chi(1+it)|^4 |M_\chi(1+it)|^2\,dt\\
 &\hspace{12mm}\ll_\epsilon (QU)^\epsilon\|b\|_\infty^2
 \left(\frac{QU}{MN_1^2}\big(1+M^2(QU)^{-1/2}\big)+\frac1{U_0}\right).
 \end{aligned}
\]
The sum includes principal and imprimitive characters. The same
estimate holds with $\log n$ inserted in $N_\chi$. Choose
$Q=\lceil L^D\rceil$, $U=8X^\tau$, $U_0=X^{B-\delta}$ with
$0<\delta<B$, then $0<\epsilon<(B-\delta)/\tau$. Thus
$Q\le U^\epsilon\le U_0$ eventually. Positivity allows us to retain
one character at cost $\varphi(q)=X^{o(1)}$. Both length exponents
are at most $\tau$ by Poisson summation and the block bound.

For $a_i,a_j>0$ split both supports into boundedly many dyadic
shells, using complete shells for the smooth free amplitude. Mellin inversion of the smooth amplitude
leaves the unweighted sum on each shell. For fixed Mellin frequency
$u$ put $t'=t+\xi_i+u$. The twist on a dyadic shell then acquires
the phase $m^{-i(\xi_j-\xi_i-u)}$ in its coefficient, independent of
the selected point. H\"older against the absolute Mellin transform
allows us to estimate each shifted fourth power separately. The tail
$|u|>V^{1/2}$ is negligible to arbitrary power accuracy. Translation
on each sign of $t$ preserves spacing, and the $O(V^{1/2})$ shifts leave the unit
neighbourhoods in $[U_0,U]$ after reflection at negative heights,
where we conjugate both character and coefficients.

Apply unit-interval Sobolev to $N_\chi^2 M_\chi$. For the first term
of its derivative use
$2|N_\chi N_\chi'|^2\le |N_\chi|^4+|N_\chi'|^4$, invoking both
versions of the estimate. In the second, differentiation of the twist
costs $O(L)$ in its coefficients. We obtain, up to
$X^{O(\epsilon)+o(1)}$ on the right,
\[
 X^{B-4\beta_i-2\beta_j+o(1)}
 \le \sum_{t\in\mathcal T}|F_i(t)|^4 |F_j(t)|^2
 \ll X^{\tau-2a_i-a_j+(2a_j-\tau/2)_+}+X^{-B+\delta}.
\]
The left exponent exceeds $-B$ by $2(B-2\beta_i-\beta_j)>0$.
Choose $\delta$, then $\epsilon$, small enough that the last term
is negligible even with the losses. Taking the limit in $X$ first
and then letting these parameters decrease to zero gives
\[
 2d_i+d_j\le\tau-B+(2a_j-\tau/2)_+.
\]
The slopes in $\tau$ are $1/2$ and $1$. Replacing $\tau$ by $t_0$
therefore gains at least $(t_0-\tau)/2$, even across the change of
slope. This strict gain proves~\eqref{eq:9} and will exclude the
four-pivot case. Both fourth moments used the position of the interval.

\subsection{Saving powers of the logarithm}\label{sec:3.3}

Suppose $B=0$, so that the $X^{o(1)}$ losses in the preceding estimates
would be too expensive. For a positive-length factor whose dyadic value is
$V_i=X^{-o(1)}$, the dual Hilbert space inequality gives
\[
                          \#\mathcal T\, V_i^2\ll L^{O(1)}.
\]
Indeed the coefficient vector has squared norm $\ll L^{O(1)}/M_i$. The Gram
matrix of the vectors $(n^{-it})_{n\asymp M_i}$ has absolute row sums $O(M_i
L+\#\mathcal T\,M_i X^{-\delta_i})$ for some $\delta_i>0$. The diagonal
costs $O(M_i)$. For $1\le|\Delta|\le c_0 M_i$ with small absolute
$c_0$, the phase derivative is monotone and has distance
$\asymp|\Delta|/M_i$ from the integers. The first derivative
bound~\cite[Theorem~2.1]{GK} gives $O(M_i/|\Delta|)$, summable
at cost $O(M_i L)$ by spacing.
For larger differences apply the high derivative estimate of
Section~\ref{sec:2}. Thus $\#\mathcal T\,V_i^2\ll L^{O(1)}(1+\#\mathcal
T\,X^{-\delta_i})$. The second term is absorbed since $V_i=X^{-o(1)}$.

Where all free lengths are at most $t_0$ in exponent, there are at least
three positive-length factors with the pointwise logarithmic savings of
Section~\ref{sec:2}. Count free factors of positive length, full blocks and
positive-length solitary incomplete blocks. The only uncounted positive
lengths are terminal incomplete blocks, each charged to a preceding
full block of its own rough variable. With at most two counted factors
the total would be at most $2t_0+8\eta<1$. For two such
factors the displayed inequality gives $\#\mathcal T\,V_1 V_2\ll L^{O(1)}$.
The third factor gives arbitrary logarithmic decay pointwise. This
contradicts failure after any of the fixed logarithmic losses.

Fix the desired error and the logarithmic costs of separation and
level selection before choosing $E$. Only the derivative order need
depend on a positive limiting length. Any resulting saving by a power
of $X$ beats the fixed logarithmic losses. We can now divide by $B$
in analysing the remaining failures.

\section{Classifying the exceptional products}\label{sec:4}

We now work on a centred interval. By Section~\ref{sec:3.3} and Poisson
summation we need only consider $B>0$. The first bound in~\eqref{eq:6}
applies to any product with less than half the total loss. If two such
products account for all but one factor, then~\eqref{eq:4} forces the
omitted factor to have $d_i\ge c$. This observation leads to a
classification by the ways in which a partial sum of the shares can cross
$1/2$.

Call an index active if $\beta_i>0$. Write $w_i=\beta_i/B$ on the active
indices, so the shares sum to one. Zero shares have zero length exponent by
Section~\ref{sec:3.1}. We omit these zero shares from all orderings and
partitions below, since they contribute nothing to~\eqref{eq:4}.
An active index $i$ is a \emph{pivot} if the
remaining indices split into two sets $S,U$ with both shares strictly below
$1/2$. Equivalently some ordering jumps strictly across $1/2$ on adding $i$.
This property is monotone in the share. If $w_j\ge w_i$ and $i$ is a pivot,
replacing $j$ by $i$ on the side containing $j$ proves that $j$ is a pivot
too.

In this section length means the exponent $a_i$. A sixth and two
twelfths have equal total share in the loss, but their lengths need
not agree. An active index of zero length is still allowed. We use
the following caps.
\begin{equation}\label{eq:10}
 m_6=5t_0/13,\qquad m_8=5t_0/18,\qquad
 m_{10}=15t_0/68,\qquad m_{12}=2t_0/11.
\end{equation}

\begin{lemma}\label{lem:list}
Every centred failure with $B>0$ belongs to one of the following families.
\begin{enumerate}
\item There are five distinguished free factors such that each pair has
combined length at least $s$. The remaining length is at most
$Y=1-5s/2=7/82$.
\item There are $k\in\{6,8,10,12\}$ active factors of equal share, each of
length at most $m_k$.
\item The active shares are $k$ copies of $1/6$ and $12-2k$ copies of
$1/12$, with $1\le k\le5$. Their lengths are at most $m_6$ and $m_{12}$,
respectively.
\end{enumerate}
In families 2 and 3 every active factor is free.
\end{lemma}

We prove these necessary conditions by separating two possibilities.
If every ordering hits half exactly, the shares are equal. A strict
crossing puts the pivot in a narrow range, leaving at most five pivots.
Partitions use each index once, although the moment tests also apply
to powers.

\subsection{The two sides of a strict crossing}\label{sec:4.1}

Fix a pivot $i$ and a partition $S,U$ of the other indices witnessing the
crossing. Put $b=\beta_i,\ x=\beta_S,\ y=\beta_U,\ D=d_i$, with additive
notation for sets. By~\eqref{eq:4} and~\eqref{eq:6},
\begin{equation}\label{eq:11}
 D\ge c,\quad d_S,d_U\le T,\quad
 d_S,d_U\ge T+c-D>T/2+c.
\end{equation}
Indeed deleting $i$ leaves two sums each at most $T$. Hence $D\ge c>5\eta$,
which forces $i$ free. We can therefore apply~\eqref{eq:8} to obtain
$D<T/2$. Hence $B<t_0-2c=13/41$. Adding Huxley's bounds gives
$d_S+d_U\le T+x+y=T+B-b$, whence
\begin{equation}\label{eq:12}
                  D\ge T+c-B+b.
\end{equation}
If $b<B/6$, mean square and Huxley on the cube give $3c\le3D\le T$ and $D\le
T/6+b$. Then~\eqref{eq:12} implies $B\ge5T/6+c>t_0-3c$, whereas $T\ge3c$
implies $B\le t_0-3c$. Thus $w_i\ge1/6$.

We claim $B>10/41=t_0-3c$. Suppose the reverse. Equations~\eqref{eq:8}
and~\eqref{eq:12} give $b<B-T/2-c\le B/4$, strictly below the
quarter even at $B=10/41$. Thus we may test the square in~\eqref{eq:6},
obtaining
\[
             D\le5T/16+b/2\qquad\text{or}\qquad D\le8b-5B/4.
\]
Since $b\ge B/6$, the first alternative and~\eqref{eq:12} require
$B\ge11T/16+c+B/12$. The right side exceeds $B$ by at least
$1/1968$. The second requires $b\ge(T+c+B/4)/7>2/41$.
For either side of the crossing, with value $d$ and loss $x'$, the last
bound in~\eqref{eq:6} requires one of
\begin{equation}\label{eq:13}
             x'\ge2d-5T/4,\qquad x'\ge d/8+5B/16.
\end{equation}
Since $d_S+d_U\ge3T/2+c$, the two first choices, two second choices, and one
of each give, respectively,
\[
 x+y\ge T/2+2c,\quad
 x+y\ge (3T/2+c+5B)/8,\quad
 x+y\ge 2c-T/8+5B/16.
\]
In the mixed case assign the largest permissible $d$, namely $T$,
to the coefficient $1/8$. Subtract $B-2/41$ from each bound.
The three affine differences are positive at zero and equal to
$5/82,5/656,0$ at $10/41$. Even equality in the last comparison
is impossible, since $x+y=B-b<B-2/41$.

Thus
\[
     10/41<B<13/41,\qquad 2c<T<3c.
\]
By~\eqref{eq:11}--\eqref{eq:13}, on each of the two sides
\begin{equation}\label{eq:14}
           x'/B\ge9/26,\qquad a=d+2x'\ge s.
\end{equation}
For the first branch in~\eqref{eq:13}, use $x'\ge2c-T/4=B/4+2c-t_0/4$ and
$a\ge5d-5T/2$. The second gives $x'\ge B/4+t_0/16+c/8$ and
$a\ge5t_0/8+5c/4$. These give the stated bounds throughout the window.

Each pivot itself has length $a_i\ge c+B/3$. Every factor now has $d_i<T/2$,
including nonfree factors by $5\eta<c$. \emph{Any two shares sum to at most
half}, since otherwise the complement has $d\le T$ and the pair has $d<T$,
contradicting~\eqref{eq:4}.

\subsection{Exact half partitions}\label{sec:4.2}

In a partition into two sets of share $1/2$, suppose entries on opposite
sides have shares $u>v$. The larger is a pivot, since removing the smaller
from its half and then adding the larger produces a strict crossing. Its two
sides have shares $1/2-v$ and $1/2-u+v$. Equation~\eqref{eq:14} gives
\begin{equation}\label{eq:15}
                         v\le2/13,\qquad u-v\le2/13.
\end{equation}
Consequently two pivots on opposite sides must have equal share, since both
are at least $1/6>2/13$. Two nonpivots on opposite sides must also be equal,
by the same exchange. These observations apply to every exact split.

If there are no pivots, every ordering hits half exactly. Exchanging unequal
opposite entries would produce a pivot, so all shares are equal, and their
number $k$ is even. For $k\le4$, the total $d$ is at most
$4\max(T/2,5\eta)<2T+c$, using~\eqref{eq:8} and the block bound.

For $k\ge14$, the power $r=k/2-1$ has share $r/k\ge3/7$, so $r a_i\le
h(r/k)<r/k$, impossible on summation. For $k=6,8,10,12$ the bound $g(r/k)/r$
gives exactly~\eqref{eq:10}.

Now suppose there is at least one pivot, and let $k$ be the number of pivots. Their
minimum share implies $k\le5$, as six would force six equal shares and no
strict crossing.

\subsection{Five pivots}\label{sec:4.3}

If every triple of pivots has share above $1/2$, its complement has share
below $1/2$. Every pair of pivots has share strictly below half, since the
other three already exceed half. For any pair, take a third pivot as the
crossing index with that pair on one side. The opposite side is the
complement of the triple. By~\eqref{eq:14} every pair has length at least
$s$. Each of the five lengths occurs four times in the ten
inequalities, leaving at most $1-10s/4=Y$ for the other factors.

Otherwise a triple has share exactly $1/2$. The equality of opposite pivots
forces all five pivots to have share $1/6$. The nonpivots total $1/6$, with
at least two terms since otherwise all six shares would be equal and no strict
crossing would be possible. Here they might all lie on the same side of every exact split,
so~\eqref{eq:15} alone does not show they are equal.

Let $P_*$ be the average length of the five pivots. Suppose a nonpivot has
share $v<1/12$ and length $x_*$, and all remaining nonpivots together have
length $y_*$. To any two pivots append two copies of the chosen factor, or
append all the other nonpivots. Both resulting shares are strictly below
half. Averaging the mean-square inequalities over the pairs gives
\[
 \begin{aligned}
 2P_*+2x_* &\le T+2B(1/3+2v),\\
 2P_*+y_* &\le T+2B(1/2-v).
 \end{aligned}
\]
The last inequality of~\eqref{eq:6} on the pair alone gives
$2P_*\le\max(5t_0/8+5B/24,5B/6)$.
Adding this to half the first averaged bound and the whole second
bound eliminates $v$ and gives
\[
 1=5P_*+x_*+y_*
     \le\max(17t_0/8+B/24,\ 3t_0/2+2B/3)<1
\]
since $B\le13/41$. Thus every nonpivot has share at least $1/12$. Their
total forces two nonpivots of share $1/12$ each.

\subsection{One to four pivots}\label{sec:4.4}

If two pivots sum to $1/2$ and $k\ge3$, the exact split puts pivots on both
sides. They all have share $1/4$. Four would give no pivot. With three, each
nonpivot has share in $[1/4-2/13,2/13]$ by~\eqref{eq:15}, since it is
opposite a pivot. Since $2/13<1/4$ and $3(1/4-2/13)>1/4$, their total of
$1/4$ forces exactly two nonpivots. Their cubes both have share below half.
Thus the total $d$ is at most $3T/2+2T/3<2T+c$.

In the remaining cases divide the pivots between two sides of share strictly
below $1/2$, as evenly as possible in number. For $k=1$ the pivot
share is at most $1-2(9/26)=4/13$ by~\eqref{eq:14}. For $k=2$ use one on each side
even if their sum is half. For $k=3,4$ use the strict pair bounds. Append
the nonpivots in any order to the first side. It must reach half exactly, as
a strict crossing would make a nonpivot a pivot. The first side starts below
half and would finish above half. Hence each half contains a nonpivot. By
the exchange argument all nonpivots have a common share $v$, and all pivots
have a common share $u$ (trivially if $k=1$). Here $u>v$ by monotonicity and
equality symmetry. In particular~\eqref{eq:15} applies.

Let $E_*$ be the maximum $d$ among the nonpivots. Remove one nonpivot from
each half. Applying mean square to the remaining two products gives
$2T+c\le2T+2E_*$. If $v<1/12$, the sixth power gives $E_*\le T/6<c/2$,
impossible. Thus
\[
                           1/12\le v\le2/13.
\]

\paragraph{Four pivots.} The number of nonpivots is even by the two-pivot
split. With at least four nonpivots the lower bounds $4/6+4/12=1$
force exactly four twelfths. With two, $2u+v=1/2$ and $v<1/6$
give $u>1/6$. Any pair of pivots is then a side of a strict crossing,
by taking a third as in Section~\ref{sec:4.3}. Two disjoint pairs
leave $a'+a''\le1-2s$ for the nonpivot lengths. Testing each cube
gives $a',a''\le h(6/13)/3<t_0/4+c/2$.

Use the same pivot attaining the largest pivot value $D_*$ twice in
\eqref{eq:9}, once with each nonpivot as twist. The hypothesis is
$2u+v<1$, satisfied since $2u+v=1/2$. For the two nonpivot values
$d',d''$ we have $2T+c\le4D_*+d'+d''$. Adding the two strict
inequalities now forces
\[
 c < (2a'-t_0/2)_+ + (2a''-t_0/2)_+.
\]
If at most one term is positive, the right side is strictly less than $c$ by
the individual length bound. If both are positive their sum is at most
\[
                  2(a'+a'')-t_0\le2(1-2s)-t_0=c.
\]
Here equality in the last step is precisely why we need the strict
sign in~\eqref{eq:9}.

\paragraph{At most three pivots.} We show that $u$ is an integer multiple of
$v$. With one pivot, subtract the two half sums. With three, do the same in
the split of one pivot against two. With two pivots, the split with one on
each side gives $1/2=u+jv$ for an integer $j$. There is also a split with
both on the same side. If $2u=1/2$ this is immediate, and if $2u<1/2$ start
with both pivots and append nonpivots until reaching exactly half. Hence
$1/2=2u+j'v$ and $u=(j-j')v$. By $u>v$,~\eqref{eq:15} and $2v\ge1/6>2/13$,
the multiple is 2. The half partition now gives
\[
          v=1/(2\ell),\quad u=1/\ell,\quad \ell\in\{4,5,6\},\quad
          n=2\ell-2k
\]
where $n$ counts the nonpivots. The case $\ell=6$ is on the list.

Write $D_*$ for the largest pivot $d$ and $E_*$ as above. We have $2T+c\le
kD_*+nE_*$. The power $\ell-1$ gives $E_*\le T/(\ell-1)$. Twisting the pivot
attaining $D_*$ by the factor attaining $E_*$ is legitimate since
$2u+v=5/(2\ell)<1$.

\emph{The case $\ell=4$.} For $k\ge2$ the sum $kD_*+nE_*$ is at most
$7T/3<2T+c$. For $k=1$ the factor attaining $E_*$ has length $E_*+B/4$.
Thus~\eqref{eq:9} gives
\[
 2D_*+E_*\le T+(2E_*-T/2)_+.
\]
If the positive part vanishes, $E_*\le T/4$ and $D_*+6E_*\le T/2+11T/8$.
Otherwise $D_*\le T/4+E_*/2$. Combining $2T+c\le D_*+6E_*$ with $E_*\le T/3$
yields
\[
 E_*\ge7T/26+2c/13,\qquad T\ge12c/5.
\]
The cube in~\eqref{eq:6} gives $E_*\le\max(5T/24+B/16,B/6)$, strictly
smaller than this lower bound throughout $[12c/5,3c]$.

\emph{The case $\ell=5$.} All nonpivot lengths are at most $m_{10}<t_0/4$ by
the fourth power. Thus $2D_*+E_*\le T$. For $k=2,3$ the total is at most
$kT/2+(10-5k/2)T/4<7T/3$. For $k=1$ we need
\[
 2T+c\le D_*+8E_*\le T/2+15E_*/2,
\]
so $E_*\ge T/5+2c/15$ and hence $T\ge8c/3$. The fourth power gives
$E_*\le\max(5T/32+B/20,7B/40)$, strictly smaller on $[8c/3,3c]$.

After substituting $B=t_0-T$, compare the lower bound with each
affine branch separately. At the two endpoints the gaps above the
larger branch are $13/3280,5/533$ for $\ell=4$ and $3/1640,47/6560$
for $\ell=5$.

\subsection{Returning to rough variables}\label{sec:4.5}

For the mixed shares use the square of each sixth and the fifth power of
each twelfth in~\eqref{eq:7}, giving~\eqref{eq:10}. Since $2m_{12}\le m_6$,
each twelfth accounts for at most $m_6/2$ in length.
Deleting any active factor leaves at most eleven such units, so its
length is at least $1-11m_6/2=21/1066>5\eta$. In the equal cases
use $1-(k-1)m_k>5\eta$.
Consequently these factors are free.

Each rough variable from $D_0$ has positive length at least $\eta$, and
contains only one free factor. In cases 2 and 3 of the list, the rough
lengths are exactly the active lengths. Any extra rough variable
would consist entirely of factors of zero limiting length.
In case 1, the five pivots are in distinct rough variables. Including the
other factors in these variables can only increase the pair lengths. The
remaining rough variables together have length at most $Y$. This proves
Lemma~\ref{lem:list} and its interpretation for the original rough
variables.\hfill$\square$

\section{A signed lower weight}\label{sec:5}

A prime is unaffected by subtracting products of two or more
prime-power weights. When these weights are expanded in rough
variables, the sign relative to the original coefficient depends on
the number of blocks. We exploit this dependence to cancel the
contributions in Lemma~\ref{lem:list}.

Use normalised coordinates $v_i=\log n_i/\log n$ for $n_1\cdots n_r=n$. They
sum to one. For $n\asymp X$ define
\begin{equation}\label{eq:16}
 A^-(n)=P(n)-\sum_{r=5}^{12}\frac1r\sum_{n_1\cdots n_r=n}
                 C_r(v)\prod_i P(n_i).
\end{equation}
The $C_r$ are smooth, symmetric and nonnegative. Thus $A^-=1$ on
primes and $A^-\le0$ on integers with two distinct prime divisors.
On higher prime powers only the positive part matters. It is at most
$P(n)\le1$, with total $O(\sqrt X L)$ on the whole dyadic interval.

Put $\rho=10^{-6}$. On five variables include in $C_5$ a term $0\le F\le1$,
equal to one on a neighbourhood of the region where every pair has sum at
least $s$, zero unless every pair exceeds $s-\rho$. Take the product over
pairs of smooth cutoffs that are one from $s-\rho/2$ upwards.

Each other term is described by a list of upper bounds on the slots. Given
base caps and outer caps, use a smooth function in $[0,1]$, equal to one if
the entries can be matched below the midpoints of the two cap lists, zero
unless a matching exists strictly below the outer caps. For instance use
$1-\prod_\sigma(1-\prod_i f_i(v_{\sigma(i)}))$, where $f_i$ is one up to the
midpoint of the two caps for slot $i$ and zero from the outer cap onwards.
The product of complements avoids counting several matches more than
once. For each list add the function to $C_r$ with the indicated
multiplier.

Two twelfths fit under the cap of a sixth, suggesting the following
digits. For the outer caps replace each $m_j$ by $m_j+\rho$, also
in sums, so digits 3 and 4 both gain $2\rho$.
\[
           1\mapsto m_{12},\qquad 2\mapsto m_6,\qquad
           3\mapsto m_6+m_{12},\qquad 4\mapsto 2m_6.
\]
Superscripts on digits in Table~\ref{tab:caps} indicate repetition.

\begin{table}[htbp]
\centering
\caption{Terms in the kernels $C_r$ in addition to $F$. Each row contributes its multiplier times the smooth matching function.}\label{tab:caps}
\begin{tabular}{clc}
\toprule
$r$ & Base caps & Multiplier\\
\midrule
5 & $2^4,4$ & $1/3$\\
7 & Six copies of $m_8$ and one of $2m_8$ & $1/4$\\
9 & Eight copies of $m_{10}$ and one of $2m_{10}$ & $3/16$\\
7 & $1^2,2^5$ & $7/9$\\
7 & $1^3,2^3,3$ & $23/240$\\
8 & $1^5,2^2,3$ & $55/1512$\\
10 & $1^8,2^2$ & $83/3888$\\
11 & $1^{10},2$ & $1/32$\\
12 & $1^{12}$ & $1/32$\\
\bottomrule
\end{tabular}
\end{table}

All other terms are zero. All slots on these supports stay a fixed positive
distance above $\eta$, by subtracting the other caps from one, or by the
bound $\min_i v_i\ge(4(s-\rho)-1)/3$ for $F$.

\subsection{The coefficient to cancel}\label{sec:5.1}

Expand each $P$ in~\eqref{eq:16} as the formal logarithm. A block
of size $l$ has $l!$ orders and a divisor $l$ from the logarithm,
leaving $(l-1)!$ cyclic orders. Label the $m$ rough variables from
$D_0$ and write $x_i$ for their logarithms divided by $\log n$.
Relative to the coefficient of $P$, the terms subtracted have ratio
\begin{equation}\label{eq:17}
 \mathcal R(x)=
 \sum_{\pi}\frac{(-1)^{r-1}(r-1)!}{(m-1)!}
          \biggl(\prod_{B'\in\pi}(|B'|-1)!\biggr)\,
          C_r\big((x_{B'})_{B'\in\pi}\big),\qquad r=|\pi|,
\end{equation}
where $C_r=0$ for every unused value of $r$. The sum runs over set partitions $\pi$ and
$x_{B'}$ is the sum in the block. We average over ordered tuples,
multiplying both averaged coefficients by $m!$. This convention also
works for repeated integer values. The denominator is
$(-1)^{m-1}(m-1)!$. In the numerator the $r$ slots give
$r!/r=(r-1)!$ and the block signs multiply to $(-1)^{m-r}$.
The net coefficient is therefore the old one times $1-\mathcal R$.
We need this factor to vanish on a neighbourhood of each limiting tuple.

Suppose first that five factors are distinguished. A block containing two
distinguished labels has length at least $s$. The digit list $2^4,4$ cannot
have any such block, because $2(m_6+\rho)<s$. With no merger of
distinguished labels, it would require four distinguished slots of length at
most $m_6+\rho$, impossible since $2(m_6+\rho)<s$. The term $F$ cannot have
a merger either, since each slot is below $1-2(s-\rho)<s$ by pairing the
other four. Any term with at least seven slots needs two blocks containing
only extra labels. The sum of the two smallest possible slots exceeds $Y$ in
every such term, as is checked by subtracting the largest $r-2$ outer caps
from one.

Only the term $F$ with one distinguished label in each of its five blocks
remains. Its value is one for every assignment of the extra labels.
Root each cycle at its unique distinguished label. For $j$ extras
one orders the labels and cuts the list into five possibly empty
strings. There are
$j!\binom{j+4}4$ choices. Hence their contribution to~\eqref{eq:17} is
\[
 \frac{4!}{(j+4)!}\,j!\binom{j+4}4=1
\]
for every $j\ge0$.

\subsection{Finite cancellation on the other families}\label{sec:5.2}

For $k=6,8,10$ equal shares use $k$ labels of size 1 and cap $m_k$.
For mixed shares use $k$ labels of size 2 and $12-2k$ of size 1.
In the latter case a block of label sum $j$ has length at most
\[
          U(j)=\lfloor j/2\rfloor m_6+(j\bmod 2)m_{12}
\]
since $2m_{12}\le m_6$. We use these same bounds for twelve equal shares, represented
by twelve labels of size 1. In the other equal cases take $U(j)=jm_k$.
If $K$ is the total label sum, then $1-U(K-j)$ is a lower bound for
the length of the block.

For each sorted list of sums on cycles, compare sorted upper bounds to the
base caps. If they fit, the cutoff is identically one nearby, since the
inner plateau extends to the midpoints. Otherwise a sorted lower bound
exceeds an outer cap, or the sum of the coordinatewise minima of the sorted
upper bounds and outer caps is below one. These tests certify vanishing
nearby. Sorting is valid because order statistics are monotone in each
argument. For $F$ on a five-block partition, the first two block upper
bounds already sum to less than $s-\rho$ except for five pairs in the
equal-ten case, where $1-6m_{10}>s$.

The recurrence for counting cycles sets one label aside, chooses
$j_i$ of the $n_i$ remaining labels of each size $i$, and puts them in its
cycle with multiplier $(\sum j_i)!\prod_i\binom{n_i}{j_i}$. Recurse on the
unused labels and sort the resulting cycle sums. This counts precisely the
factorial products in~\eqref{eq:17}. The script checks all lists and the
total $m!$ of cycle counts.

For six and eight equal shares the single pair merger gives 1. Indeed there
are $\binom{k}{2}$ ways of choosing the pair, with a ratio $(k-2)!/(k-1)!$
per choice, multiplied by $2/k$. For ten, the five-pair term contributes
$9!!\,4!/9!=1/16$, and the single pair merger contributes $5(3/16)=15/16$.
For a mixed example, five sixths and two twelfths give $2/9$ from
five cycles and $7/9$ from seven. Table~\ref{tab:cycles} groups the
negative contributions from even numbers of cycles in one column.

\begin{table}[htbp]
\centering
\caption{Contributions to~\eqref{eq:17} for $k$ labels of size 2 and $12-2k$ labels of size 1, grouped by the number $r$ of cycles.}\label{tab:cycles}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{cccccc}
\toprule
$k$ & $r=5$ & $r=7$ & $r=8,10,12$ & $r=11$ & Total\\
\midrule
0 & $1/16$ & $7/8+23/24$ & $-55/72-83/288-1/32$ & $3/16$ & 1\\
1 & $1/16$ & $35/48+23/32$ & $-385/864-83/864$ & $1/32$ & 1\\
2 & $29/432$ & $35/54+115/216$ & $-55/243-83/3888$ & 0 & 1\\
3 & $9/112$ & $5/8+253/672$ & $-55/672$ & 0 & 1\\
4 & $4/35$ & $2/3+23/105$ & 0 & 0 & 1\\
5 & $2/9$ & $7/9$ & 0 & 0 & 1\\
6 & 1 & 0 & 0 & 0 & 1\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The centred integral}

The open plateaux turn the limiting calculation into exact
cancellation. On a common partition symmetrise the rough tuples and
combine their coefficients by~\eqref{eq:17}. Expand the M\"obius
factors, discarding boxes on whose original support $1-\mathcal R$
vanishes identically. Only then separate the remaining factors
and take absolute values.

Suppose the centred bound fails and select a box as in
Section~\ref{sec:3}. Poisson summation disposes of a long free
factor and Section~\ref{sec:3.3} excludes $B=0$. On the resulting
subsequence the dimension is fixed. Since $\log n=L+O(1)$, each
rough coordinate has limit the sum of its factor exponents and
varies by $O_\eta(1/L)$ across the supported box.
Lemma~\ref{lem:list} and the open plateaux put the entire box
eventually inside a region of cancellation, contradicting its
retention. Vanishing only at the limiting point would give no such
logarithmic accuracy.

Consequently for each fixed $A,D$, taking $E$ sufficiently large,
\begin{equation}\label{eq:18}
 \int_{L^E\le |t|\le X^\tau}
 \left|\sum_n A^-(n)b_0(n/X)\chi(n)n^{-1-it}\right|dt\ll L^{-A}
                       \qquad(q\le L^D).
\end{equation}

\section{A Fourier majorant}\label{sec:6}

The upper sieve needs a different estimate. Near $a/q+\xi$ the Mellin
interval can be centred at height approximately $2\pi|\xi|X$, much greater
than its length. We therefore seek a decomposition in which the position of
the interval plays no role. We give a split using only~\eqref{eq:6} there.

\subsection{A split on translated intervals}\label{sec:6.1}

Suppose a product as in Section~\ref{sec:3} has been split into two groups
each of length exponent at least $t_0$, and the larger group (either in a
tie) contains a factor of exponent $0<a_*\le c$. If $B>0$, the mean square
forces each group to have share exactly half, since a share $w<1/2$ gives
length at most $t_0-(1-2w)B<t_0$. Write $v$ for the share of this small
factor, positive by Section~\ref{sec:3.1}.

For $v\ge1/12$ the rest of its group has share at most $5/12$, so the whole
group has length at most $c+h(5/12)<1/2$. For $0<v<1/14$ use
$j=\lceil1/(2v)\rceil-1$, fixed on the limiting configuration. Then
$3/7<1/2-v\le jv<1/2$. The $j$-th power gives $a_*<v$,
while the rest has share $1/2-v>3/7$ and hence length below $1/2-v$. For
$1/14\le v<1/12$, concavity gives
\[
           a_*+a_{\rm rest}
       \le \tfrac16 h(6v)+h(1/2-v)\le\tfrac76 h(3/7)<1/2.
\]
Here the weighted average of $6v$ and $1/2-v$ with weights $1/7$ and $6/7$
is $3/7$. All possibilities contradict the choice of a larger group. This
works on any translated time interval as in Section~\ref{sec:3}.

\subsection{Nonnegative divisor weights}\label{sec:6.2}

We mark subsets of the prime divisors with total length at most
$1/2$. Upper endpoints of the intervals containing the marked
primes enforce this budget. Lower endpoints restrict the possible
counts of available primes. To count the marked subsets with
nonnegative total weight we use fourteen intervals with endpoints
$b_1=c<\cdots<b_{15}=1/4$ given by
\[
 \begin{aligned}
 4920(b_1,\ldots,b_{15})={}&(360,410,492,533,574,615,656,697,\\
                            &\phantom{(}738,820,902,984,1066,1148,1230).
 \end{aligned}
\]
The integer array \texttt{NUM} in the companion file \texttt{verify.py}
specifies the coefficients. Order the vectors
\[
              j\in\mathbb{Z}_{\ge0}^{14},\qquad
              \sum_i j_i b_{i+1}\le 1/2
\]
lexicographically by $(j_{14},\ldots,j_1)$, starting with the zero vector.
Here $v$ is a vector of counts. Write $\lambda_j$ for the
corresponding entry of \texttt{NUM} divided by $10^6$ and put
\[
                   Q(v)=\sum_j\lambda_j\prod_i\binom{v_i}{j_i}.
\]
The upper endpoints give the integer budget $2460$ for $j$ on
multiplication by $4920$, hence 827 coefficients. The strict inequality
$\sum_i b_i v_i<1$ gives budget $4919$ for $v$. Enumerating each
coordinate from zero to the remaining allowance gives $127\,154$
nonnegative integral vectors. Summation over the admissible subvectors
of each $v$ gives $\lambda_0=1$ and minimum zero for the integer
$10^6Q(v)$.

Choose a smooth $g_0\in[0,1]$ equal to one up to $X^c$, zero from $2X^c$
onwards. Take disjoint smooth $h_i\in[0,1]$ supported on
$[3X^{b_i},X^{b_{i+1}}]$, equal to one on $[4X^{b_i},X^{b_{i+1}}/2]$, all
with uniformly bounded scale derivatives $(u\,d/du)^j$ at each fixed order $j$.

Label the distinct prime divisors of $n$ independently, with probability
$h_i(p)$ of label $i$, otherwise unlabelled. Denote the counts by $v_i$. For
$X/2<n<2X$, any nonempty labelling gives
$n\ge3^{\sum v_i}X^{\sum b_i v_i}$, hence $\sum b_i v_i<1$. Define
\[
 U(n)=R(n)\prod_{p\mid n}(1-g_0(p))\,\mathbb E Q(v).
\]
This is nonnegative. For a prime in our interval the count vector vanishes
and $U=1$. For analysis we use the convolution
\begin{equation}\label{eq:19}
 A^+= R*\exp_*(-g_0P)*
        \left(\sum_j\lambda_j\mathop{*}_{i=1}^{14}
                  \frac{(h_iP)^{*j_i}}{j_i!}\right).
\end{equation}
The products $g_0P,h_iP$ are pointwise on the whole argument,
including at prime powers. On a squarefree rough
integer each marked group of $j_i$ primes contributes $\prod h_i(p)$ after
division by $j_i!$. The other primes contribute $\prod(1-g_0(p))$ by the
first two convolutions. Since $g_0h_i=0$, the latter product can be taken
over all primes dividing $n$. Summing over the choices gives exactly the
binomial expectation defining $U$ by independence. Both weights
vanish outside the support of $R$ and are $O_\eta(1)$ by bounded
rough multiplicity. They may differ at multiples of prime squares,
so on an interval of length $O(H)$ the absolute discrepancy is
\begin{equation}\label{eq:20}
 O_\eta\left(\sum_{X^\eta<p\ll\sqrt X}(H/p^2+1)\right)
                       \ll_\eta H X^{-\eta}+\sqrt X.
\end{equation}

\subsection{The two types of product}\label{sec:6.3}

Fix $\tau<b_*<t_0$. Expand the logarithms and separate as in
Section~\ref{sec:2}, reserving the free variable $m$ from the first $R$. If
its scale is at least $X^{b_*}$, call the box Type I. The centred estimate
for this box follows by Poisson summation, since
$q|t+\xi_i|/M\ll X^{\tau-b_*+o(1)}$ for its scale $M$.

Otherwise start a group with the factors from the marked $h_iP$ slots of
total exponent at most $1/2$. Adjoin other factors except $m$ until the
product of the scales reaches $X^{t_0}$, if it has not already done so. This
is possible since $1-b_*>t_0$. The marked group alone reaches at
most $1/2$. If an increment is needed, the last factor comes from
$g_0P$ or a block of the first $R$, of exponent at most $c$.
Thus the two Type II groups have limiting exponents in
$[t_0,t_0+c]=[t_0,1-t_0]$.

The side containing $m$ has length at least $t_0>b_*$. Its other
factors therefore have total length at least $t_0-b_*>0$, with
boundedly many factors, each of length
at most $c$. If the opposite side is strictly larger, its length is above
$1/2$. The marked factors alone cannot supply this length, so this
side too contains an added factor of length in $(0,c]$. In a tie use the side of
$m$. All free lengths in a Type II box are at most $t_0$ in the limit, since
the marked slots have lengths at most $1/4$, the unmarked corrections at
most $c$, and $m$ at most $b_*$.

Sections~\ref{sec:3.3} and~\ref{sec:6.1} therefore save arbitrary powers of
$L$ for the absolute product on any translated interval of length $X^\tau$
at the indicated heights. The estimates are uniform by the same subsequence
argument as for~\eqref{eq:18}. This proves~\eqref{eq:18} with $A^+$ as well,
and the stronger translated bound for its Type II boxes.

\section{Additive estimates and Mellin inversion}\label{sec:7}

The direct bilinear estimate leaves arcs wider than those in
\eqref{eq:2}. We first locate these arcs and then use the translated
estimate to narrow them.
\subsection{Away from small denominators}\label{sec:7.1}

We estimate the sum in~\eqref{eq:2} with $A^+$ in place of $U$, an
admissible change by~\eqref{eq:20}. The contribution of a Type I box is
bounded, up to powers of $L$, by
\begin{equation}\label{eq:21}
           \sum_{d\asymp D_1}d_j(d)\min(H/D_1,1/\|d\alpha\|),
                      \qquad D_1\ll X^{1-b_*},
\end{equation}
where $d_j$ is a fixed ordered divisor function and $\|\cdot\|$ denotes
distance to the nearest integer. Fix the other variables, of product
$d$, before separating smooth weights. They have at most $d_j(d)$
choices. No block comparison involves $m$. Its sum has support of
length $O(H/D_1)$ and uniformly bounded variation in the amplitude,
so partial summation gives the geometric progression bound. Here
$D_1\ll HX^{-\delta}$ for some $\delta>0$ since $b_*>1-\theta$,
and the cap absorbs rounding at an endpoint.

For Type II let $M_1 M_2\asymp X$ be the two lengths. All smooth weights
apart from the short test may be separated. Grouped coefficients are bounded
by fixed divisor functions independently of the twists. Cauchy in the first
variable, expansion, and partial summation bound the squared modulus by
\begin{equation}\label{eq:22}
 X L^{O(1)}
 \left(\frac{H}{M_2}+
       \sum_{1\le j\le C_\psi H/M_1}
             \min(H/M_2,1/\|j\alpha\|)\right).
\end{equation}
Cauchy costs $O(M_1 L^{O(1)})$ for the first coefficients.
For each difference $j$ the second coefficients have correlation
$\ll M_2 L^{O(1)}$ by Cauchy and the divisor second moment.
The two tests meet only for $|j|\ll H/M_1$, on a first-variable
interval of length $O(H/M_2)$. The first term in~\eqref{eq:22}
accounts for $j=0$. The scale of each
group is at most $X^{1-t_0+o(1)}$, which is $O(HX^{-\delta})$ for some
$\delta>0$.

For $(a,q)=1,\ q\ge2,\ |\alpha-a/q|\le q^{-2}$,
\[
       \sum_{1\le j\le V}\min(U,1/\|j\alpha\|)
                 \ll (UV/q+V+q)\log(2qU)\quad(U\ge1).
\]
Use blocks of length $\lfloor q/2\rfloor$ with spacing $1/(2q)$.
The first block also stays this far from zero, so it costs only
$O(q\log(2q))$. Each of the $O(V/q)$ subsequent blocks costs
$O(U+q\log(2q))$. In~\eqref{eq:21} apply Cauchy with the divisor
second moment, bounding one copy of the minimum by $H/D_1$.
In~\eqref{eq:22} take $U=H/M_2$, $V\asymp H/M_1$. Dividing the
squared Type I and II bounds by $H^2$ gives, up to powers of $L$,
\[
 \frac1q+\frac{D_1}H+\frac qH,\qquad
 \frac{M_1+M_2}H+\frac1q+\frac{Xq}{H^2}.
\]
Apply Dirichlet approximation with denominator bound $\lfloor H/L^K\rfloor$
for~\eqref{eq:21} and $\lfloor H^2/(XL^K)\rfloor$ for~\eqref{eq:22}.
Both tend to infinity since $2\theta>1$. For $q>L^K$ the first
and last denominator-dependent terms are $O(L^{-K})$ in each bound.
Choosing $K$ to absorb the square root and summation losses gives
$O_A(HL^{-A})$ except on
\begin{equation}\label{eq:23}
       \alpha=a/q+\xi,\quad q\le L^K,\quad
       |\xi|\le 2L^K X/H^2
\end{equation}
for Type II, and on the narrower range $|\xi|\le 2L^K/H$ for Type I.
These ranges include the approximants with $q=1$. Outside
\eqref{eq:23} the bounds apply to the original unrestricted boxes.

\subsection{The intermediate offsets}\label{sec:7.2}

On~\eqref{eq:23} insert $\ind_{(n,q)=1}$ on the original rough weight
before splitting, since $X^\eta>L^K$. A single expanded box need
not consist of units. For Mellin inversion expand $e(an/q)$ on the
units in characters, with coefficients bounded by one and principal
coefficient $\mu(q)/\varphi(q)$. For the direct Type I estimate
below we keep the rational phase together with the unit condition.

The Mellin kernel for the reciprocal normalisation is
\[
             K_\xi(t)=\int_0^\infty\Psi(u)e(\xi u)u^{it}\,du.
\]
It is $O(H)$ and its absolute integral outside
\[
                    |t+2\pi \xi X|\le X^\tau/4
\]
is $O_A(HL^{-A})$ for any $A$. In the variable $(X/H)\log(u/X)$, after
extraction of the linear phase the remaining phase derivatives are
$O_j(1+|\xi|H^2/X)$, bounded by powers of $L$. In fact, for fixed $J_1$ the
bound after $J_1$ integrations by parts is
\[
 |K_\xi(t)|\ll_{J_1}H
 \left(\frac{1+|\xi|H^2/X}{1+|t+2\pi\xi X|H/X}\right)^{J_1}.
\]
Integration on the complement costs
$\ll_{J_1} X L^{KJ_1}X^{-(J_1-1)(\tau+\theta-1)}$.
Choose $(J_1-1)(\tau+\theta-1)>1-\theta$ to absorb also the
fixed logarithmic cost of the polynomials. The centre has size
$O(L^K X^2/H^2)$, so the retained interval lies inside $|t|\le X^2$.

For any finitely supported weight $A(n)$, with the outer cutoff included, we have
\[
 \sum_n A(n)\Psi(n)e(\xi n)
  =\frac1{2\pi}\int_{\mathbb R}\left(\sum_n A(n)n^{-1-it}\right)K_\xi(t)\,dt.
\]
This follows by ordinary Fourier inversion in $\log u$, with the Jacobian
cancelling $n^{-1}$.

For $|\xi|\le L^J/H$ with $J$ fixed, $|\xi|X=o(X^\tau)$.
The retained times are then centred, and~\eqref{eq:18} and its
upper analogue apply above $L^E$ in modulus. For
$L^J/H<|\xi|\le2L^K X/H^2$ the denominator in the kernel bound
is $\gg L^J$ on $|t|\le L^E$. This part costs
$O_{J_1}(HL^{E+C-J_1(J-K)})$ including fixed losses. For Type II
the remaining times are covered after dyadic subdivision by
Sections~\ref{sec:6.1} and~\ref{sec:6.3}.

For Type I at these intermediate offsets return to $e(\alpha dm)$
with $(d,q)=1$. Expand
$\ind_{(m,q)=1}=\sum_{r\mid(m,q)}\mu(r)$ and write $m=rm'$.
The length decreases and variation stays bounded, so~\eqref{eq:21}
applies with $r\alpha$ and the same cap. Approximate $r\alpha$
with denominator at most $\lfloor H/L^{K'}\rfloor$. A denominator
below $L^{K'}$ would give a rational within $2L^{K'}/H$.
Unless it equals $ra/q$ modulo one, the separation is at least
$L^{-K-K'}$, impossible since $r|\xi|\le2L^{2K}X/H^2$ decays by
a power of $X$. Equality implies $r|\xi|\le2L^{K'}/H$, also
impossible for $J>K'+2$.

Given $A$, choose $K$ for the initial estimate, then $E$ allowing
for $O(L^K)$ characters, then $K'$ allowing for divisors, and
finally $J$ large compared with $K,E,K'$. For separately prescribed
major arcs repeat the centred calculation with their fixed powers.
None of these choices changes the weights.

\subsection{Main terms}\label{sec:7.3}

Both main terms are densities for the sum of logarithmic prime
coordinates. For $|t|\le L^E$ return to~\eqref{eq:16} or~\eqref{eq:19}, writing
$R=\exp_* P$ in the latter. Prime powers of exponent at least two and
repetitions cost $O_\eta(X^{-\eta}L^{O(1)})$ in reciprocal summation by
$\sum_{p>X^\eta}p^{-2}\ll X^{-\eta}$. Apply Siegel--Walfisz and partial
summation in each prime. The derivatives in logarithmic coordinates cost at
most powers of $L$, as do the remaining reciprocal sums. The lower cutoff
$X^\eta$ is within the uniform Siegel--Walfisz range for $q\le L^D$. To any
prescribed logarithmic accuracy the nonprincipal terms vanish and the
principal term in the polynomial is
\begin{equation}\label{eq:24}
      \int b_0(u/X)u^{-1-it}\mathcal A_X^\pm(\log u/L)\,\frac{du}{L}.
\end{equation}
Here $v=\log u/L$ is a prime coordinate, so $du/(u\log u)=dv/v$.
The total coordinate $z=\sum v_i$ has differential $du/(Lu)$
when $u$ denotes the product. The density $\mathcal A_X^\pm(z)$
in $dz$ uses $v_i/z$ in the lower kernels. In~\eqref{eq:19}
the unmarked measure is the convolution exponential of
$(1-g_0(X^v))\ind_{v>\eta}\,dv/v$, and the marked measures are
$h_i(X^v)\,dv/v$.

Near total coordinate 1 these densities are bounded with $j$-th derivatives
$O_j(L^j)$. The single lower prime is interior, and the other lower supports
stay away from $\eta$. For the upper density the marked total is at
most half. The unmarked atom at zero therefore drops out, and we
can differentiate in one positive unmarked variable, whose cutoff
vanishes near $\eta$. Each derivative in $\log u$ supplies a factor
$1/L$ on the density. Integration by parts in~\eqref{eq:24} thus
gives $O_j(L^{-1}(1+|t|)^{-j})$, with integral beyond $L^E$ in
modulus $O_j(L^{-1-E(j-1)})$ for $j>1$.

Mellin inversion against $K_\xi(t)/(2\pi)$ gives density $\mathcal
A_X^\pm(\log u/L)/L$ in $du$. Set $\alpha_X^\pm=\mathcal A_X^\pm(1)$. Over
the short support the numerator changes by $O(H/X)$, giving an integrated
error $O(H^2/(XL))$. Keeping these $X$-dependent constants to this point
avoids requiring a rate for their convergence. Character orthogonality
at $\xi=0$ gives the factor $1/\varphi(q)$ in~\eqref{eq:1}. Since
$\psi\ge0$ there, we can use the one-sided comparison after~\eqref{eq:16},
with $\sqrt X L\ll_A HL^{-A}$ as $\theta>1/2$.
Sections~\ref{sec:7.1}--\ref{sec:7.2},~\eqref{eq:20} and
the principal character coefficient give~\eqref{eq:2}, with the major-arc
calculation available for any fixed polylogarithmic ranges.

\section{The masses of the two weights}\label{sec:8}

We now pass from the exact masses $\alpha_X^\pm$ to their limits.
On the slice of total coordinate one, positive prime coordinates
stay away from zero and their number is bounded. In each nontrivial
convolution the transition regions shrink to null sets. A solitary
unmarked prime is interior. Dominated convergence therefore applies
term by term, including for signed coefficients.

\subsection{Bounding the loss from the lower weight}

For the lower weight, writing $v_r=1-\sum_{i<r}v_i$,
\begin{equation}\label{eq:25}
       \alpha^-=1-\sum_r \frac1r
       \int_{\sum v_i=1,\ v_i>0} C_r(v)
                       \frac{dv_1\cdots dv_{r-1}}{\prod v_i}.
\end{equation}
We bound the loss by integrating over the larger regions defined by the
outer caps and by the pair inequalities. For one row of outer caps $u_1,\ldots,u_r$ write $\Delta=\sum
u_i-1$. For each row in Table~\ref{tab:caps}, $0<\Delta<\min u_i$. Given a
matching, the deficits $u_i-v_i$ have sum $\Delta$, so their volume
in the first $r-1$ coordinates is $\Delta^{r-1}/(r-1)!$, and
\[
                \prod v_i\ge\left(\prod u_i\right)(1-\Delta/\min u_i)
\]
by multiplying the factors $1-(u_i-v_i)/u_i$. Thus a row with multiplier
$\gamma$ and cap multiplicities $n_j$ costs at most
\[
  \frac{\gamma}{r}\frac{r!}{\prod_j n_j!}\,
  \frac{\Delta^{r-1}}
       {(r-1)!\,(\prod_i u_i)(1-\Delta/\min_i u_i)}.
\]
The factorial ratio counts distinct assignments. Overlaps only
increase the upper bound.

For $F$ let $s'=s-\rho$, condition on the minimum coordinate $m$, and put
$\ell=\max(m,s'-m)$. Ties have measure zero, so the five positions
of the minimum cancel $1/5$ in~\eqref{eq:25}. The other entries start
at $\ell$, which also enforces their mutual constraints. With slack
$R_*=1-m-4\ell$ the cross-section has volume $R_*^3/6$.
By concavity of the logarithm the product of the five entries is at least
$m\ell^3(1-m-3\ell)$, attained when all the slack goes to one entry.
The logarithm of this bound is concave on each interval of linearity of $\ell$. Thus
a lower bound $P_0$ is the minimum of this expression at $(4s'-1)/3,\ s'/2,\
1/5$. The slack $R_*$ increases with slope 3 and then decreases with slope
$-5$, with maximum $1-5s^\prime/2$. Integrating $R_*^3/6$ over the
two branches gives the factor $(1/3+1/5)/24=1/45$. Thus the loss
from $F$ is at most
\[
                  \frac{(1-5s'/2)^4}{45P_0}.
\]

\subsection{The Buchstab integral}

Let $D(v)$ denote the positive-coordinate density of the convolution
exponential of $\ind_{v>c}\,dv/v$. Multiply by the total coordinate,
distinguish one variable and integrate it out. The atom at zero in
the remaining exponential contributes one, so $vD(v)=1$ for
$c<v\le2c$ and $vD(v)=1+\int_c^{v-c}D(t)\,dt$ above $2c$.
Thus $D(v)=\omega(v/c)/c$, where Buchstab's function, taken
right-continuous at 1, satisfies
\[
 u\omega(u)=\begin{cases}
 0 & (u<1),\\
 1 & (1\le u\le2),\\
 1+\int_1^{u-1}\omega(t)\,dt & (u>2).
 \end{cases}
\]
The atom at the origin cannot contribute to the final density since the
marked total is at most half. Thus
\begin{equation}\label{eq:26}
 \alpha^+=\sum_j\frac{\lambda_j}{c\prod j_i!}
     \int_{\prod [b_i,b_{i+1}]^{j_i}}
          \omega\left(\frac{1-\sum v_\ell}{c}\right)\prod_\ell\frac{dv_\ell}{v_\ell}.
\end{equation}
For the empty integral use $\omega(1/c)$. All arguments lie in $[1/(2c),1/c]$.

The recursion gives $0\le\omega\le1$, $|\omega'|\le1$, $|\omega''|\le2$ in
each open unit interval, by differentiating $u\omega(u)$ and starting from
$1/u$. In fact $u\omega'(u)=\omega(u-1)-\omega(u)$ for $u>2$, and
$u\omega^{\prime\prime}(u)=\omega^\prime(u-1)-2\omega^\prime(u)$ away from
the knots. A uniform mesh of denominator 8192 includes every integer knot.
On an integration length $d$ the composite trapezoid error is at most
$d/(6\cdot8192^2)$, and the interpolation error is at most
$1/(4\cdot8192^2)$. At each node the script applies the trapezoid rule to the previously
enclosed nodes, adds the error outwards, and divides by the node
argument. The bounds are rounded outwards to multiples of $10^{-18}$. For an interval $[a,b]$ put $x=(b-a)/(b+a)$. Its
logarithmic measure is bounded by
\[
 0\le\log(b/a)-2\sum_{k=0}^{19}\frac{x^{2k+1}}{2k+1}
 \le\frac{2x^{41}}{41(1-x^2)}.
\]
Round both endpoints outwards to multiples of $10^{-24}$. Apply
the bounds on $\omega$ pointwise before integrating against the
positive product measure in~\eqref{eq:26}, reversing the endpoints
for a negative coefficient. The gap and ratio in Table~\ref{tab:mass}
use the enclosures before rounding for display.

\begin{table}[htbp]
\centering
\caption{Rational enclosures rounded outwards. The first two rows give the largest upper bounds for individual losses.}\label{tab:mass}
\begin{tabular}{lrr}
\toprule
Quantity & Lower bound & Upper bound\\
\midrule
Loss from $F$ & $0$ & $0.0039287842$\\
Loss from $2^4,4$ & $0$ & $0.0014689586$\\
$\alpha^-$ & $0.9940914585$ & $1$\\
$\omega$ on the full range & $0.5614594680$ & $0.5614594916$\\
$\alpha^+$ & $2.9771920724$ & $2.9771929782$\\
$3\alpha^--\alpha^+$ & $0.0050813975$ & $0.0228079276$\\
$\alpha^-/\alpha^+$ & $0.3339022582$ & $0.3358869619$\\
\bottomrule
\end{tabular}
\end{table}

These bounds complete the proof of Proposition~\ref{prop:two}. In particular
the local relative density exceeds $1/3$ by a fixed margin.

\clearpage
\section{A representation for each odd target}\label{sec:9}

We prove Theorem~\ref{thm:main} from Proposition~\ref{prop:two}. We first
remove the local congruence obstructions. We then pass to a compact group in
which the interval and congruence information forms the base of a projection
with connected kernel. On each relevant fibre it suffices to have density
strictly greater than $1/3$. From here on $*$ denotes convolution
with respect to Haar probability measure. We use counting measure on
the dual and write $\widehat f(k)=\mathbb E_m f(m)e(-km/M)$ on
$\mathbb{Z}/M\mathbb{Z}$.

\subsection{Residue classes}\label{sec:9.1}

Put $w=\lfloor\log\log\log X\rfloor$, $W=\prod_{p\le w}p=L^{o(1)}$. There
are three units modulo $W$ with sum $N\bmod W$. Modulo 2 use oddness. At an
odd prime choose $1,r,N-1-r$ with $r$ avoiding 0 and $N-1$. Apply the
Chinese remainder theorem. Choose representatives $c_1,c_2$ within $W$ of
$X$ and put $c_3=N-c_1-c_2$. All are within $2W$ of $X$.

Take $M=w!\lfloor4H/(Ww!)\rfloor$. Since $Ww!=X^{o(1)}$,
$WM/H\to4$. The factorial ensures that every fixed positive integer
eventually divides $M$, which will remove torsion from a quotient
of the limiting frequency group. Use centred representatives $m$
modulo $M$. Choose a real smooth function $0\le\psi_0\le1$ on
$\mathbb R$, supported in $(-1/6,1/6)$ and equal to one on
$I=[-1/8,1/8]$. On $\mathbb T$ use its periodisation. Put
\[
 \begin{aligned}
 C_X&=\frac{\varphi(W)L}{W\alpha_X^+},\\
 f_i(m)&=C_X\ind_I(m/M)\ind_{\PP}(c_i+Wm),\\
 \nu_i(m)&=C_X\psi_0(m/M)U(c_i+Wm).
 \end{aligned}
\]
Then $0\le f_i\le\nu_i$. By~\eqref{eq:1} and smooth approximation from
inside, for any fixed interval $J_0\subset I$, fixed $d$ and $r\bmod d$,
\begin{equation}\label{eq:27}
 \liminf_{X\to\infty}\frac1M\sum_{\substack{m/M\in J_0\\m\equiv r\bmod d}} f_i(m)
                 \ \ge\ \delta |J_0|/d,\qquad \delta=\alpha^-/\alpha^+.
\end{equation}
Every prime dividing $d$ eventually divides $W$. Thus $c_i+Wr$
is a unit modulo $Wd$ and $\varphi(Wd)=d\varphi(W)$ even for
repeated prime factors. For a fixed smooth approximation to
$\ind_{J_0}$ from below, rescaling by $WM/H\to4$ and shifting
by $O(W/H)$ preserve the required seminorm bounds. Its integral
in the original variable is $WM$ times its mass. After multiplying
by $C_X/M$, the main coefficient is $\alpha_X^-/(d\alpha_X^+)$
and the error is $O(\varphi(W)L^{1-A})$. Take the lower limit
with $A$ large, then exhaust $J_0$.

For any fixed $A$,~\eqref{eq:2} gives $\widehat\nu_i(k)=O(L^{-A})$ except on
disjoint arcs $|k/M-a/q|\le L^D/M,\ q\le L^D,\ (a,q)=1$ on the circle, for
some $D$. On such an arc
\begin{equation}\label{eq:28}
 \begin{aligned}
 \widehat\nu_i(k)&=\gamma_i(a,q)\widehat{\psi_0}(k-Ma/q)+O_A(L^{-A}),\\
 \gamma_i(a,q)&=\frac{\varphi(W)}{\varphi(Wq)}
       \sum_{\substack{m\bmod q\\(c_i+Wm,q)=1}}e(-am/q).
 \end{aligned}
\end{equation}
Here the hat on $\psi_0$ is the real Fourier transform and $k-Ma/q$ uses the
nearby lift.

To see this, filter $n\equiv c_i\bmod W$ by additive characters. The
resulting transform is
\[
 \frac{C_X}{MW}\sum_{j\bmod W}\sum_n U(n)
 \psi_0\left(\frac{n-c_i}{WM}\right)
 e\left(\frac{j-k/M}{W}(n-c_i)\right).
\]
A rational approximation contributing in~\eqref{eq:2} yields one
for $k/M$ on multiplication by $W$, with no increase of denominator
and width $O(WL^J/H)=O(L^J/M)$. Enlarge $D$ to cover these arcs.
They are disjoint since $M/L^{3D}\to\infty$. Starting with error
exponent $A'>A+2$ costs $O(WL^{1-A'})$ after normalisation.

Conversely, on such an arc put $h=k-Ma/q$. The phases have frequencies
\[
              \frac{j-k/M}{W}=\frac{jq-a}{Wq}-\frac{h}{WM}.
\]
Use the enlarged on-arc formula in~\eqref{eq:2}. Its rational factor
is the mean of the rational phase over units modulo $Wq$, since
reduction to the reduced denominator is onto with equal fibres.
The sum over $j$ gives $W\ind_{n\equiv c_i\bmod W}$, leaving
$n=c_i+Wm$ modulo $Wq$. Translation cancels the constant phase
at $c_i$ and the integral supplies $WM\widehat{\psi_0}(h)$.
The remaining scalar is $\varphi(W)/\varphi(Wq)$, as in~\eqref{eq:28}.

For $(W,q)=1$, a change of variable to $c_i+Wm$ gives a Ramanujan sum times
a phase, so $|\gamma_i(a,q)|=|\mu(q)|/\varphi(q)$. If $p\mid(W,q)$,
translating $m$ by $q/p$ preserves the unit condition while changing the
phase by $e(-a/p)\ne1$, so the coefficient vanishes. At $q=1$ it is 1. Thus
uniformly in centred $k$,
\begin{equation}\label{eq:29}
                 \widehat\nu_i(k)=\widehat{\psi_0}(k)+o(1),
\end{equation}
since for a surviving $q>1$ we have
$1/\varphi(q)\le1/(w-1)$ and $|k|\ge M/q-L^D$. Off the arcs
$|k|>L^D$ and the real transform decays rapidly. We need the
stronger error in~\eqref{eq:28} for the next step.

\subsection{A uniform restriction bound}\label{sec:9.2}

To control the tail of the cubic Fourier sum we need an exponent
strictly between two and three. We prove
$\sum_k|\widehat f_i(k)|^p=O_p(1)$ for every $p>2$, uniformly in $W$.
Suppress $i$. Since $\mathbb E f\le\mathbb E\nu\le1/3+o(1)$
by~\eqref{eq:29} and $\|f\|_\infty\ll L$, Parseval bounds the
contribution below $L^{-B_0}$ by $O(L^{1-B_0(p-2)})$. Choose
$B_0(p-2)>1$. For $L^{-B_0}\le\lambda\le1$ set
$S=\{k:|\widehat f(k)|\ge\lambda\}$ and $R_0=|S|$.
If $R_0>0$, align the phases to get a sum of modulus at least
$\lambda R_0$. Cauchy with weight $f$, followed by domination of
the squared polynomial integral by the one against $\nu$, gives
\[
              \lambda^2 R_0^2 \ll \sum_{k,l\in S}|\widehat\nu(k-l)|.
\]
Choose the error power in~\eqref{eq:28} above $2B_0+10$. By $1/\varphi(q)\ll
q^{-1/2}$ and disjointness, terms with $q>Q=C\lambda^{-6}$ are absorbed for
a sufficiently large fixed $C$. Indeed the discarded contribution,
including off-arc terms, is $O((Q^{-1/2}+L^{-2B_0-10})R_0^2)$ and
$Q^{-1/2}=C^{-1/2}\lambda^3$. By rapid decay and
$1/\varphi(q)\ll_\epsilon Q^\epsilon/q$ for $q\le Q$, the
remaining kernel is bounded by a constant times
\[
 Q^\epsilon\sum_{q\le Q}\frac1q
 \sum_{\substack{a\bmod q\\(a,q)=1}}
 \sum_{j\in\mathbb{Z}}\big(1+|M((k-l)/M-a/q-j)|^2\big)^{-1}.
\]
Expand the periodised last factor, with Fourier coefficients
$\pi M^{-1}\exp(-2\pi|n|/M)$ before translation, and sum over $a$
before taking absolute values. The resulting Ramanujan sum has
modulus at most $\sum_{d\mid(q,n)}d$. Writing $q=dh$ gives
$\sum_{q\le Q}q^{-1}\sum_{d\mid(q,n)}d\le(1+\log Q)D_Q(n)$,
where $D_Q(n)=\sum_{d\le Q,\,d\mid n}1$. Thus
\[
 \lambda^2R_0^2\ll_\epsilon \frac{Q^{2\epsilon}}{M}
   \sum_{n\in\mathbb{Z}}e^{-2\pi|n|/M}
     \left|\sum_{k\in S}e(kn/M)\right|^2 D_Q(n).
\]
In the measure $M^{-1}e^{-2\pi|n|/M}$ on $\mathbb{Z}$ the $j$-th moment of
$D_Q$ for fixed positive integer $j$ is $\ll_j(1+\log
Q)^{O_j(1)}+O_j(Q^j/M)$. Indeed the multiples of a least common
multiple $l$ have mass $O(1/l+1/M)$, including zero. Grouping
the $j$ divisors by their largest exponent at each prime bounds the
reciprocal sum by an Euler product with factors
$1+\sum_{a\ge1}((a+1)^j-a^j)/p^a=1+O_j(1/p)$ for $p\le Q$.

The trigonometric sum has weighted mean square $O(R_0)$ by periodicity and
supremum at most $R_0$. H\"older with exponents $j$ and $j/(j-1)$, using the
supremum for the extra powers of the trigonometric sum, gives
\[
 \lambda^2R_0^2\ll_{j,\epsilon} Q^{3\epsilon}R_0^{1+1/j}.
\]
Here $Q\ll L^{6B_0}$, so $Q^j/M=o(1)$ for every fixed $j$.
Given $2<p'<p$, choose $j>1$ large and $\epsilon>0$ small enough
that $(2+18\epsilon)/(1-1/j)<p'$. Substitution of $Q=C\lambda^{-6}$
now gives $R_0\ll_{p'}\lambda^{-p'}$. Summation over dyadic levels
bounds the $p$-th moment uniformly. From now on fix $2<p<3$.

\subsection{Sums in connected groups}\label{sec:9.3}

Once the congruence coordinates are fixed, the remaining question
concerns addition in a connected group.
\begin{lemma}\label{lem:connected}
Let $A,B,C$ be measurable subsets of a compact connected metrizable abelian
group, each of Haar measure at least $1/3+\kappa$, where $\kappa>0$. Then
$\ind_A*\ind_B*\ind_C(x)$ is bounded below at every $x$ by a positive
constant depending only on $\kappa$. Here $*$ denotes convolution with
respect to Haar measure.
\end{lemma}

This is a consequence of the continuous truncated convolution inequality in
Tao~\cite[Theorem~1.1]{Tao18}. For completeness we give a proof from
Pollard's inequality~\cite{Pollard}.

\begin{proof}
On a cyclic group of prime order $P_1$, for the ordinary representation
counts of $A+B$ and integers $1\le t\le\min(|A|,|B|)$, Pollard's inequality gives
\[
       \sum_x\min(t,r_{A+B}(x))\ge t\min(P_1,|A|+|B|-t).
\]
Restrict to the reflection of the third set about the target, losing at most
$t$ per omitted point. Thus the number of triples of sum $x$ is at least
\[
 t\min\bigl(|C|,\, |A|+|B|+|C|-P_1-t\bigr).
\]
Reserve a margin by putting $\kappa'=\kappa/4$. For densities
at least $1/3+\kappa'$ take $t=\lfloor\kappa' P_1\rfloor$.
For large $P_1$ the count divided by $P_1^2$ is at least
$(\kappa'/2)\min(1/3+\kappa',2\kappa')$.

On a torus $\mathbb{T}^d$ take homomorphisms from groups of growing
prime order. For a finite list of nonzero integer characters choose
$P_1$ larger than the list size and large enough that each character
remains nonzero modulo $P_1$. Their hyperplanes cannot cover the
vector space. Send the generator to $v/P_1$ with $v$ outside their
union. Exhausting the lists gives weak convergence to Haar by
orthogonality. For sets with null boundary and densities at least
$1/3+\kappa/2$, the pulled-back densities eventually exceed
$1/3+\kappa'$. Translate the target to zero. The triple bound passes
to the limit under product measures because each coordinate and the
negative sum have Haar marginal, so the boundary preimages are null.

For a general compact connected group approximate the three indicators
in $L^1$ by real trigonometric polynomials. For each use a level
in $(1/3,2/3)$ with null level set. The superlevel set differs
from the original by at most three times the approximation error
in measure. Project jointly onto the characters used. The image
is a connected closed subgroup of a finite torus, hence a torus,
possibly trivial. The approximating sets there have null boundary
and retain the margin $\kappa/2$ for small enough errors.
By telescoping, the triple integral changes by at most the sum
of the three symmetric differences, uniformly in the target.
Letting the errors tend to zero proves the claim.
\end{proof}

\subsection{Exact representations}\label{sec:9.4}

Suppose an unbounded sequence of odd targets has no desired
representation. The limiting group must record the large Fourier
coefficients of each of the three functions as well as the interval
and residue coordinates. For each $f_i$ list the frequencies in
decreasing order of Fourier modulus, breaking ties arbitrarily.
Adjoin the fixed integers and every fixed rational multiple of $M$,
each eventually defined. There are countably many integral combinations.
By a diagonal subsequence, each relation modulo $M$ holds eventually
or fails eventually, and the bounded Fourier coefficients of the three
functions converge at each combination. Let $\Gamma$ be the group
generated by these sequences modulo eventual equality and let $G$ be
its compact metrizable dual.

Evaluate each trigonometric polynomial on the cyclic groups using
representatives of its finitely many frequencies. Stabilisation and
orthogonality give its Haar average on $G$ in the limit. Write
$\Lambda_i$ for the limit of the averages weighted by $f_i$, and
$x$ for the circle coordinate of frequency 1. For each polynomial $P$,
\[
 0\le \Lambda_i(|P|^2)\le\int_G|P|^2\psi_0(x)\,d\mu_G.
\]
Indeed this holds in the limit by domination by $\nu_i$ and~\eqref{eq:29}.
Every sequence not eventually equal to a fixed integer escapes all bounded
sets of centred representatives by stabilisation. Thus the limiting
majorant has exactly the Fourier coefficients of $\psi_0(x)$.
Cauchy gives $|\Lambda_i(P)|^2\le\Lambda_i(1)\Lambda_i(|P|^2)$.
The $L^2$ representation theorem gives a density $F_i$. Uniform
approximation of square roots extends positivity and domination to
nonnegative continuous tests, so $0\le F_i\le\psi_0(x)$ almost
everywhere. Testing off the closed interval $I$ gives support in $I$.

The subgroup generated by the fixed integers and rational multiples of $M$
is $\Delta=\mathbb{Z}\oplus\mathbb Q/\mathbb{Z}$. Indeed a relation
$j+aM/q=0\bmod M$ forces $q\mid a$ on dividing by $M$ and taking
a limit, and then $j=0$. The quotient $\Gamma/\Delta$ is torsion-free.
Indeed, if $dk=j+aM/q\bmod M$ eventually, the factorial in $M$
ensures $dq\mid M$ eventually. Reduction modulo $d$ gives $d\mid j$.
Subtracting $j/d+aM/(dq)$ from $k$ leaves a multiple of $M/d$.
One of the $d$ possible choices stabilises, proving $k\in\Delta$.

By Pontryagin duality $G$ projects to
$\widehat\Delta=\mathbb{T}\times\widehat{\mathbb{Z}}$, with the second
factor the profinite completion, and the kernel is connected. Indeed the
kernel is dual to the torsion-free quotient. This quotient is a
directed union of free abelian groups of finite rank, so its dual is an
inverse limit of tori with surjective transition maps. Haar
measure disintegrates over this projection as translates of Haar measure on
the kernel.

Write $D_i$ for the fibre average of $F_i$. On the base, the
weighted measures converge against characters, hence against
continuous functions, to $D_i$ times Haar measure. This limit is
dominated by Haar measure. Intervals with rational endpoints in
$I$ times residue cylinders modulo $d$ therefore have null boundary
for the limit. The frequencies $aM/d$ detect the cylinders via
$e(am/d)$, so~\eqref{eq:27} passes to these rectangles. Common
refinements and measure approximation extend the lower bound to
Borel subsets of $I\times\widehat{\mathbb Z}$. Thus $D_i\ge\delta$
almost everywhere there. For $0<\epsilon<(3\delta-1)/2$ the
fibre measure $s_i$ of $\{F_i>\epsilon\}$ satisfies
\[
 \delta\le D_i\le\epsilon+(1-\epsilon)s_i,\qquad
 s_i\ge(\delta-\epsilon)/(1-\epsilon)>1/3.
\]

Disintegrate the product measure over pairs of base points. Restrict
both circle coordinates to $[-1/32,1/32]$, a set of pairs of measure
$1/256$. Their negative sum has circle coordinate in $I$. By Fubini
and translation invariance almost every pair satisfies the three fibre
bounds. For each such pair choose origins on the first two fibres
and their negative sum on the third. Lemma~\ref{lem:connected} on
the kernel gives a lower bound for the fibre integral of $\epsilon^3$
times a positive constant independent of the origins. Consequently
\begin{equation}\label{eq:30}
                   \int_{G^2} F_1(u)F_2(v)F_3(-u-v)\,du\,dv>0.
\end{equation}

It remains to identify~\eqref{eq:30} with the limit of the exact cyclic counts
\[
 \frac{1}{M^2}\sum_{m,n\bmod M} f_1(m)f_2(n)f_3(-m-n)
          = \sum_{k\bmod M}\prod_{i=1}^3\widehat f_i(k).
\]
Let $E_R$ be the union of the first $R$ frequencies in each of the
three lists. By Section~\ref{sec:9.2}, for $k\notin E_R$ each
$|\widehat f_i(k)|\ll R^{-1/p}$. Apply this bound to the power
$1-p/3$ of each factor and H\"older to the remaining powers. Uniformly
in $M$,
\[
 \sum_{k\notin E_R}\prod_{i=1}^3|\widehat f_i(k)|
 \ll R^{-(3-p)/p}
 \prod_{i=1}^3\left(\sum_k|\widehat f_i(k)|^p\right)^{1/3}
 \ll R^{-(3-p)/p}.
\]
For fixed $R$ the coincidences in $E_R$ stabilise, so the sums over
distinct entries converge. Any nonzero limiting coefficient, even
at a combination of listed frequencies, stays bounded away from
zero along the sequence. Its rank is bounded by the restriction
estimate. Since each possible equality stabilises, the frequency
eventually equals one of these finitely many entries. The product
of the limiting transforms is absolutely summable by two $\ell^2$
bounds and one supremum. Letting $R$ tend to infinity therefore gives
the full Fourier sum on $G$. The first two densities have continuous
convolution by continuity of translation in $L^2$. Convolution with
the third preserves continuity, so inversion at zero gives~\eqref{eq:30}.

Thus the cyclic count is positive along the subsequence for all sufficiently
large $N$. This contradicts the absence of representations, since for
$|m_i|\le M/8$ the sum has modulus at most $3M/8<M$, so a cyclic
zero sum is an integer zero sum. Indeed
$p_i=c_i+Wm_i$ then satisfy
\[
      \sum_i p_i=N,\qquad |p_i-X|\le2W+WM/8=(1/2+o(1))X^\theta<N^\theta .
\]
This completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\section{What happens at the endpoint}\label{sec:10}

The strict inequality comes from the moment estimates. The two
sieve masses still satisfy $3\alpha^->\alpha^+$ at the boundary.
At $\theta=22/41$ there is also no room to choose
$1-\theta<\tau<t_0$ for the Mellin truncation and then
$\tau<b_*<t_0$ for the split.

To examine the moment estimates, vary the height exponent $t$,
put $T=t-B$ and use the corresponding bounds, including $h_t$
from~\eqref{eq:7}, with the strict fourth-moment tests relaxed to
weak inequalities. Then $\sum d_i=2T+1-2t$. Keep the sieve kernels,
caps, $s,\rho$ and interval endpoints fixed. The following exponents
satisfy necessary conditions for a failure. They neither construct
large values nor give an obstruction to the representation itself.

\subsection{Five equal factors and the density comparison}

For $t=34/75$, $B=4/15$ take five equal lengths $a_i=1/5$ and equal
losses $\beta_i=B/5$. Then $d_i=7/75$ and $2d_i=T$. For a pair,
$d=T=8\beta-5B/2$, whereas $5T/8+\beta/2=17/100<T$ in~\eqref{eq:6},
with $\beta=8/75$. The mean square and the second large-values branch meet at $T=14/75$.
The one-factor twist gives $3d_i=7/25\le9/25$.
Only the singleton partition can contribute to~\eqref{eq:17}.
Since $1/5>m_6+\rho$ the digit row vanishes, whereas $2/5>s$
makes $F=1$. Thus the lower weight cancels the entire coefficient.

For comparison, consider the exponent obtained by taking absolute
values in the explicit formula for the Riemann zeta function.
Let $N(\sigma,U)$ count its zeros with real part at least $\sigma$
and ordinate of modulus at most $U$. At height
$U=X^{1-\theta+o(1)}$, a zero in a strip of width $o(1)$ starting
at a fixed $\sigma<1$ contributes at most $X^{\sigma-1+o(1)}$
relative to the interval length. The bound
$N(\sigma,U)\ll U^{A(1-\sigma)+o(1)}$ therefore gives the upper
exponent
\[
                 (1-\sigma)\bigl(A(1-\theta)-1\bigr)+o(1).
\]
Guth and Maynard's estimate combined with Ingham's for
$\sigma\le7/10$ gives $A=30/13$~\cite[Theorem~1.2 and (1.4)]{GM}.
The sign changes at $17/30$. For $\theta=22/41$ the expression in
parentheses is $37/533>0$, so this particular bound forces no
power saving. It gives no lower bound for a zero sum. A prime
number theorem would also require uniformity near 1 and control
of truncation.

\subsection{Four larger and two smaller factors}

At $t=19/41$ put $B=13/41$ and $T=6/41$. Consider the following
six factors of two types, denoted by $P_*$ and $S_*$.
\[
\begin{array}{c@{\qquad}ccccc}
\toprule
 \text{Type}&\text{Number}&a_i&\beta_i&d_i&w_i\\
\midrule
 P_*&4&15/82&9/164&6/82&9/52\\
 S_*&2&11/82&8/164&3/82&8/52\\
\bottomrule
\end{array}
\]
Their lengths sum to one. A product with $i$ factors of type $P_*$
and $j$ of type $S_*$ has less than half the loss precisely when
$9i+8j<26$. The table gives all nonempty possibilities, allowing
repetitions. Entries in the last four columns are in units of $1/82$.
The three bounds are the right sides of~\eqref{eq:6}, in order.
\[
\begin{array}{cc@{\qquad}cccc}
\toprule
 i&j&d&\text{Mean square}&\text{Huxley}&\text{Guth--Maynard}\\
\midrule
 0&1&3 &12&10&19/2\\
 0&2&6 &12&14&23/2\\
 0&3&9 &12&18&31\\
 1&0&6 &12&21/2&39/4\\
 1&1&9 &12&29/2&47/4\\
 1&2&12&12&37/2&35\\
 2&0&12&12&15&12\\
\bottomrule
\end{array}
\]
We have $2d_{P_*}=T$ and, crucially,
\[
  2d_{P_*}+d_{S_*}=\frac{15}{82}
       =T+2a_{S_*}-\frac{t}{2}.
\]
All four ordered type choices satisfy the non-strict twisted bound.
Even if one permits a longer product as the twist, each additional
factor decreases $d_{\rm twist}-2a_{\rm twist}$, and the shortest
factor already has length greater than $t/4$. The two smaller lengths
sum to $1-2s$. Thus the strict contradiction of
Section~\ref{sec:4.4} would reduce to $c\le 2(1-2s)-t=c$.

The coefficient also survives. Merging the two smaller factors
leaves four singletons whose pair sums are $s$, so $F=1$.
Merging unlike types leaves a pair of sum $26/82$, and merging two
larger factors leaves a pair of sum $22/82$. Both sums are below
$s-\rho$. The other five-variable
kernel requires four entries below $m_6+\rho$. This is impossible since $15/82>m_6+\rho$ and there are
only two smaller factors. There is no six-variable kernel. The
sole surviving merger gives $\mathcal R=4!/5!=1/5$ in~\eqref{eq:17},
leaving four fifths of the original coefficient.

\newpage
\subsection{Seven equal factors}

At $t=13/28$ and $B=1/4$, seven equal lengths $1/7$ with losses
$B/7$ give $d_i=1/14$ and $T=3/14$. Products of up to three
factors satisfy~\eqref{eq:6}. For three factors there is equality
in both the mean-square and Huxley bounds. Four factors already
exceed half the loss. The fourth-moment tests hold. In any partition
into five blocks there are at least two singletons, so $F=0$.
The digit row cannot accommodate a triple or two pairs, and each
seven-slot row requires an entry smaller than $1/7$. Thus every
correction vanishes. At this height $h_t(3/7)=3/7$. In the upper
weight the identity $2t_0+c=1$ leaves no room to increase the height
while retaining the same cutoff.

\section{A consequence for primes in centred intervals}\label{sec:11}

A representation of the prescribed kind gives a prime close to any
large real centre. The condition on the sum improves the constant
obtained by looking at just one of the three summands.

\begin{corollary}
Suppose the conclusion of Theorem~\ref{thm:main} holds at an exponent
$0<\theta<\log 2/\log 3$. Then for every sufficiently large real $x$
there is a prime $p$ with $|p-x|<x^\theta$.
\end{corollary}

\begin{proof}
Choose an odd integer $N$ nearest to $3x$, so $|x-N/3|\le1/3$.
The deviations $p_i-N/3$ sum to zero. If none is zero, two have
the same sign. The sum of their absolute values is the absolute value
of the third deviation, at most $N^\theta$. Thus in either case
some prime $p$ satisfies
\[
 |p-x|\le 1/3+N^\theta/2
       =(3^\theta/2+o(1))x^\theta<x^\theta.\qedhere
\]
\end{proof}

Theorem~\ref{thm:main} supplies the hypothesis for
$22/41<\theta<\log 2/\log 3$. For the one-prime problem,
Baker, Harman and Pintz~\cite[Theorem~1]{BHP} already give
a prime in $[x-x^{0.525},x]$ for sufficiently large $x$.
The point of the implication is the factor $1/2$ from the sum
constraint. At a hypothetical exponent below $1/2$, taking $x$ midway between
successive squares would put a prime strictly between them, since the
distance to each square is asymptotic to $\sqrt{x}$. The range proved
here stays above $1/2$.

\section*{Scope of the computation}

The companion file \texttt{verify.py} supplies the array \texttt{NUM}.
It checks scalar comparisons in the classification, finite cycle
sums and cutoff tests in~\eqref{eq:17}, the 827-term binomial
transform on $127\,154$ admissible vectors and rational bounds for
the sieve integrals. It also tests the indicated powers in the
three examples of Section~\ref{sec:10}, the four ordered twists
for six factors and twists of lengths one to four for seven factors.
The insertion formula is tested for $0\le j\le31$ and proved for
arbitrary $j$ in Section~\ref{sec:5.1}. The classification of
orderings, the analytic estimates and the passage to individual
targets are proved in the text.

\section*{Author Contributions and Use of AI}

Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}